%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{iftex}
\ifPDFTeX
 \IfFileExists{lmodern.sty}{\usepackage{lmodern}\usepackage[T1]{fontenc}}{}
\fi
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={When Second Moments Move: Sharp Thresholds for Online Spectral Selection and Adaptive Tight-Frame Discrepancy},pdfauthor={Kevin Cui},pdflang={en-US}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\KL}{\operatorname{kl}}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\la}{\lambda}
\newcommand{\mcp}{\mu}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\pref}{\preccurlyeq}

\title{\bfseries When Second Moments Move:\\Sharp Thresholds for Online Spectral Selection\\and Adaptive Tight-Frame Discrepancy}
\author{Kevin Cui}
\date{December 28, 2026}
\begin{document}
\maketitle
\begin{abstract}
If an adversary reveals rank-one unit projections one by one under the
promise that they will complete an exact tight frame of redundancy $N$
in $\mathbb{R}^d$ or $\mathbb{C}^d$, can a player who signs each vector
irrevocably match the dimension-free $O(\sqrt{N})$ offline bound of
Kadison--Singer? We prove that the answer is no: exact terminal
tightness still forces minimax online signing discrepancy of order
$\min\{N,\sqrt{N\log d}\}$ uniformly for $d\ge 8$ and $N\ge 1$, yet
positive rank-one structure strictly improves the leading constant below
the $\sqrt{2N\log d}$ barrier of general Hermitian signing. When
$N/\log d\to\infty$, the ratio of the tight-frame value to
$\sqrt{2N\log d}$ lies asymptotically between $1/\sqrt{2}$ and $0.832$,
and converges to the exact constant $1/\sqrt{2}$ whenever all unsigned
prefixes stay within a prescribed $o(N)$ window dominating
$\sqrt{N\log d}$ around the scalar matrix of the same trace. More
generally, we establish a sharp separation between announced and
adaptive second moments for online vector selection: with announced
second moments, the exact minimax value of every ordered eigenvalue
$\lambda_j(S)$ is the $j$th largest zero of the mixed characteristic
polynomial, whereas with moving moments and $j=o(d)$ the sharp
asymptotic excess is a Poisson large-deviation threshold under
trace-bounded conditional means (requiring no norm cap on individual
offers) and a binomial threshold for moving subspaces, yielding the
sharp $\sqrt{2\log d}$ value for online Hermitian signing already for
real traceless rank-two matrices and quantifying intermediate $R$-batch
disclosures. The tight-frame upper bound controls the curvature of a
moving-metric trace potential via spectral-subspace overlap, while the
lower bounds pair oppositely ordered signed spectra and a
multiplicity-regrouping adversary. The uniform $1/324$ and dense $1/2$
tight-frame lower bounds, together with key scalar and overlap
reductions, are formally verified in Lean~4 without custom axioms.
\end{abstract}

\section{Introduction}

Knowing which subspaces will appear, before choosing inside them, cuts
the worst-case spectral concentration of an online selection from
$\sqrt{K\log d/2}$ down to $\sqrt{2K}+1$---and even an exact terminal
tight-frame promise cannot restore the dimension-free $O(\sqrt{N})$
offline signing bound of Kadison--Singer. To see the mechanism in its
simplest form, suppose an adversary repeatedly shows a player two
orthogonal unit vectors in $\R^d$ and asks for one of them, with each
pair allowed to depend on every previous choice. Write $P_i$ for the
projection onto the plane shown at time $i$, and promise that
$\sum_i P_i=K I_d$. How much can the chosen directions concentrate on a
single line?

Let $S$ be the sum of the projections onto the chosen lines.
If the planes are announced before play, the player can keep
$\la_1(S)-K/2$ at most $\sqrt{2K}+1$, even if the adversary chooses the
bases of these planes during play. If the planes themselves can change
in response to the player, the answer for even $d\to\infty$ and $K/\log d\to\infty$ is
\[
                  (1+o(1))\sqrt{K\log d/2}.
\]
This gap holds for the terminal matrix, with the same total exposure in
every direction and the same number of rounds. Our results identify the
value also at the transition $K\asymp\log d$ and in the saturation regime
$K\le\log_2 d$.

The distinction concerns which \emph{second moments} are available
before play. The adversary may choose the distribution itself adaptively
in both models. We first state the general results and then explain the
mechanisms behind the gap.

A second question concerns a stream with an exact terminal constraint.
The player must sign each unit projection on arrival, knowing that
the sum of the unsigned projections will be $NI_d$. One might expect
this promise to help the player, especially when the projections
are very small after normalization. Theorem~\ref{th:frame} gives a
terminal separation from the offline bound even under that promise.
The positive rank-one structure permits a strict improvement
over the leading constant for general Hermitian signing. A further
constraint on the unsigned prefixes gives the sharp constant in
Theorem~\ref{th:balanced}. Sections
\ref{sec:frames}--\ref{sec:balanced} give the proofs, with the formal
verification boundary in Section~\ref{sec:certificates}.

\subsection{The rules and the values}
We use $\F=\R$ or $\C$ and order eigenvalues in decreasing order.
At step $i$ the adversary supplies a finite distribution on vectors
$v\in\F^d$ with second moment $D_i=\E vv^*$. The player sees the
distribution, chooses a support point $v_i$, and adds $X_i=v_iv_i^*$
to $S$. Expectations over an offer refer to its given weights.
The player is free to choose any point of positive weight.
The adversary observes that choice before the next step.
All budget constraints apply on every play. We write $S_t=\sum_{i\le t}X_i$
and use $S$ at the end of a finite play. A value is the infimum, over
deterministic strategies, of the worst terminal payoff. Each lower bound
below is implemented by an adversary that works against all plays,
including all outcomes of private random choices.

All logarithms are natural. The parameter
\[
                             L=\log(d/j)
\]
will tend to infinity in our asymptotic results. In particular, $j$ may
grow with $d$. Each statement with a free budget holds along every
sequence of the indicated budgets. Upper strategies may depend on the
budget and the target index.

\begin{theorem}[Announced second moments]\label{th:ann}
Let $D_1,\ldots,D_m$ be prescribed positive semidefinite matrices, known
to both players. For each $j$ the value with payoff $\la_j(S)$ equals
the $j$th largest zero, counted with multiplicity, of
\begin{equation}\label{eq:mcp}
 \mcp[D_1,\ldots,D_m](z)=
 \left.\prod_{i=1}^m(1-\partial_{w_i})
 \det\left(zI+\sum_{i=1}^m w_i D_i\right)\right|_{w=0}.
\end{equation}
The value is unchanged if every nonzero $D_i$ must be presented by
exactly $\rk D_i$ vectors, each of squared norm $\tr D_i$.
For $D_i=P_i/q$ with $P_i$ a rank-$q$ projection, these offers are
uniform orthonormal bases of its range. Over $\C$, for a specified $j$,
the adversary can force equality on every play.
\end{theorem}

For $0<p<1$ put
\[
 \KL(a,p)=a\log(a/p)+(1-a)\log((1-a)/(1-p)),\qquad 0\le a\le1,
\]
with the continuous convention at the endpoints. For a positive integer
$K$ define
\begin{equation}\label{eq:bin}
 x_p(K,L)=K\max\{a-p:p\le a\le1,\ K\KL(a,p)\le L\}.
\end{equation}

\begin{theorem}[Moving subspaces]\label{th:flat}
Fix an integer $q\ge2$, assume $q\mid d$, and put $p=1/q$.
At every step the offer consists of unit vectors with
$D_i=P_i/q$, where $P_i$ is a rank-$q$ orthogonal projection.
The adaptive adversary must have $\sum_iP_i=K I_d$ for an integer $K\ge1$.
Let $V_q(d,K,j)$ be the value with payoff $\la_j(S)-Kp$. Then
\[
 V_q(d,K,j)\le x_p(K,L),\qquad
 V_q(d,K,j)=(1+o(1))x_p(K,L)\quad(L\to\infty).
\]
Equality holds at every $d\ge j q^K$. The same conclusions hold
when the offers must be uniform orthonormal bases over $\C$, and
over $\R$ whenever a real Hadamard matrix of order $q$ exists.
In the real unrestricted model the lower bound needs fewer than
$2q$ vectors per offer.
\end{theorem}

Here the number of moves is $Kd/q$ by taking traces. In the regime
$K/L\to\infty$ the threshold is asymptotic to
$\sqrt{2Kp(1-p)L}$. This follows from the Taylor expansion of
$\KL(\cdot,p)$ at $p$. For the announced version with the same
projections, Theorem~\ref{th:ann} and the bound of Marcus, Spielman and
Srivastava \cite[Theorem 5.1]{MSS} give
$\la_1(S)\le(\sqrt{K/q}+1)^2$ by normalization.
In particular, every realized sequence of pairs in the lower bound of
Theorem~\ref{th:flat} admits a much better offline choice in the dense
regime.

We also allow positive semidefinite matrices of arbitrary rank as offers.
Write $D_i=\E X_i$ for the mean of the current offer. For $b>0$ define
$x(b,L)$ as the nonnegative solution of
\begin{equation}\label{eq:poisson}
               (b+x)\log(1+x/b)-x=L.
\end{equation}

\begin{theorem}[Trace budget]\label{th:trace}
Suppose $\tr D_i\le1$ at every step and $\sum_iD_i\pref bI_d$.
Each offer is finite. Its individual matrices need not satisfy a norm cap.
The value $V(d,b,j)$ for $\la_j(S)-b$ satisfies
\[
 V(d,b,j)\le x(b,L),\qquad
 V(d,b,j)=(1+o(1))x(b,L)\quad(L\to\infty,\ b\ge1).
\]
For the lower bound one may require real rank-one actions of norm
at most one and equality $\sum_iD_i=bI_d$. The upper strategy for
$L>0$ uses one linear minimization over the offer per round, in
exact real arithmetic. Proposition~\ref{prop:bit} gives a polynomial
bit implementation with additive slack for rational inputs.
\end{theorem}

For $b=1$ this gives $(1+o(1))L/\log L$. For $b/L\to\infty$ it
gives $(1+o(1))\sqrt{2bL}$. The comparison with Theorem~\ref{th:ann}
is especially simple when $b=1$ and the offers are rank one.
Every announced schedule with total mean $I$ has largest-root bound
four by \cite{MSS}. The adaptive value grows without bound.

\begin{theorem}[Online signing]\label{th:sign}
A player must sign Hermitian matrices $A_i$ on arrival.
Assume $\sum_i A_i^2\pref I_d$ on every play.
As $d$ tends to infinity, the minimax terminal norm of the signed sum is
\[
                           (1+o(1))\sqrt{2\log d}.
\]
The upper bound $\sqrt{2\log(2d)}$ holds at every prefix.
The lower bound holds at the terminal time with real traceless rank-two
matrices, exact total quadratic variation $I_d$ for even $d$, and
arbitrarily small individual norms.
\end{theorem}

A unit-norm tight frame of integer redundancy $N$ is a list of
unit vectors $w_i$ with $\sum_i w_iw_i^*=NI_d$. In the next game the
player is told $N,d$ and must sign $w_iw_i^*$ on seeing $w_i$.
The adversary must complete the frame on every play. The horizon
is therefore exactly $Nd$.

\begin{theorem}[Adaptive tight frames]\label{th:frame}
Let $F(d,N)$ be the value for the terminal norm of the signed sum of
the frame projections. As $d\to\infty$, uniformly for positive integers
$N$,
\[
                F(d,N)\asymp\min\{N,\sqrt{N\log d}\}.
\]
For all $d\ge8$ and $N\ge1$ the implicit lower constant may be
taken to be $1/324$. Along every sequence with $d\to\infty$ and
$N/\log d\to\infty$,
\[
 \frac1{\sqrt2}\ \le\
 \liminf\frac{F(d,N)}{\sqrt{2N\log d}}\ \le\
 \limsup\frac{F(d,N)}{\sqrt{2N\log d}}\ \le\
 c_*<0.832 .
\]
Here $c_*$ is given in~\eqref{eq:star}. The lower bounds hold over
$\R$ and the upper bounds over $\C$. The upper bounds hold at every prefix.
\end{theorem}

Write $F_W(d,N)$
for the same terminal game with the additional constraint
\begin{equation}\label{eq:balanced}
               \norm{G_j-(j/d)I}\le W\quad(0\le j\le Nd),
           \qquad G_j=\sum_{i\le j} w_iw_i^* .
\end{equation}
The final identity $G_{Nd}=NI$ is still required exactly.

\begin{theorem}[Nearly scalar prefixes]\label{th:balanced}
Suppose $L=\log d\to\infty$, $N/L\to\infty$ and
\begin{equation}\label{eq:window}
             \sqrt{NL}=o(W),\qquad W=o(N).
\end{equation}
Then
\[
                    F_W(d,N)=(1+o(1))\sqrt{N\log d}.
\]
The upper bound holds for complex vectors and requires only
$W=o(N)$ in the dense regime. The lower bound uses real vectors.
\end{theorem}

For every completed frame a choice made offline has norm at most
$4\sqrt N$ by Kyng, Luh and Song \cite{KLS}.
Thus exact tightness and equal vector lengths allow a loss of order
$\sqrt{\log d}$ for irreversible signing. Even in the regime
$N/\log d\to\infty$, where each vector of the normalized frame
has vanishingly small squared length $1/N$, this gap occurs at the
last step. Completing a nearly tight frame requires care because signed
corrections can undo a large discrepancy created earlier.
In Section~\ref{sec:frames} we give a completion that records the
possible cancellation in a second subspace.

We quantify intermediate information in Theorem~\ref{th:batches}.
If the second moments are disclosed in $R=o(\log(d/j))$ batches,
with $b/R$ bounded away from zero, the sharp excess for rank-one
selection under the trace budget is $(1+o(1))(R+2\sqrt{bR})$.

\subsection{Methods and related work}
The announced game uses multi-affinity and real-rootedness from the
interlacing method of Marcus, Spielman and Srivastava \cite{MSS}.
The upper bound is the corresponding selection argument.
For the reverse inequality the adversary preserves the value of a
conditional polynomial at a threshold. An equal-diagonal decomposition
makes the number of roots above that threshold invariant under every
choice. The exact formula retains the full sequence of second moments.
Replacing them by scalar matrices of the same traces can change the
largest mixed root, as shown by Xu and Xu \cite{XX}.

The upper bounds with unannounced moments use trace exponentials,
following the matrix pessimistic estimators of Wigderson and Xiao
\cite{WX} and the matrix concentration framework of Tropp
\cite{Tropp,TroppF}. Under an expected trace constraint a menu can
contain extremely large matrices. A supporting line for
$s/(\exp(\theta s)-1)$ gives a linear selection rule in this case.
For diagonal menus of unit coordinate projections, the problem contains
online rounding of fractional machine assignments. In the unrelated-machine setting the deterministic rounding
lower bound of Lattanzi et al.\ \cite{LLMV} and upper bound of
Li and Xian \cite{LX} give order $\log d/\log\log d$.
Our result concerns the size of the
excess as a function of the budget and eigenvalue index, with no bound
on the largest offer in Theorem~\ref{th:trace}.

Our lower bounds use the eigenbasis construction of Srivastava and
Trevisan \cite[Section 4]{ST}. They rotate a flat basis into a current
eigenbasis in an online sparsification game, forcing a characteristic
polynomial update independent of the chosen column. We use this update
inside small subspaces. At the end of a phase we regroup equal
eigenvalues across different subspaces. The number of distinct count
vectors grows polynomially in the number of phases for fixed $q$.
This leaves enough dimensions to realize an exponentially small tail
of a scalar distribution. Regrouping makes the lower bound uniform
even when $K$ grows arbitrarily quickly compared with $d$.

Our signing potential belongs to the matrix hyperbolic cosine
method of Zouzias \cite{Zou}. The random input models of
Kunisky and Zhang \cite{KZ} and K{\i}z{\i}lda\u{g} and Li \cite{KL}
differ from the adaptive model used here. The offline rank-one
theorem of Kyng, Luh and Song \cite{KLS} and the recent work of
Song and Yue \cite{SY} address signings with the entire list
available. Theorem~\ref{th:frame} concerns exact terminal frame
constraints on a stream. In a partial frame, the loss from completion
is controlled by the deficit in the test direction alone. This allows
us to retire directions and to regroup the remaining ones according
to two signed spectra. On the upper side, a rank-one increment probes
two spectral measures at the same vector. Bounding their combined
mass is what improves the general signing estimate.

\section{Announced second moments}

We start with an elementary decomposition lemma. It will matter that the
number of children of a node can be fixed in advance.

\begin{lemma}\label{lem:diag}
Let $D\ne0$ be positive semidefinite of rank $r$ and trace $\tau$.
Let $\ell$ be a real affine functional on self-adjoint matrices.
There is a representation
\[
 D=\sum_{i=1}^r a_i v_i v_i^*,\qquad
 a_i>0,\qquad \sum_i a_i=1,\qquad \norm{v_i}^2=\tau,
\]
such that $\ell(v_iv_i^*)=\ell(D)$ for every $i$.
Over $\C$ two affine functionals may be specified simultaneously.
\end{lemma}
\begin{proof}
Write $\ell(B)=c+\tr(HB)$ and consider on the range of $D$ the
traceless matrix
\[
         D^{1/2}\big(H-\tr(HD)I/\tau\big)D^{1/2}.
\]
It has an orthonormal basis of zero diagonal. Indeed there is a unit
vector of zero quadratic form between the extreme eigendirections.
After compression to its orthogonal complement the trace is still zero,
so induction applies.

For two traceless Hermitian matrices on a complex space a common unit
vector of zero quadratic forms exists as well. Among positive
semidefinite trace-one matrices pairing to zero with both, choose an
extreme point. The set is compact and contains the normalized identity.
A point of rank $k\ge2$ admits a nonzero Hermitian perturbation on its
range preserving all three linear constraints, since $k^2>3$.
Both signs of a sufficiently small perturbation preserve positivity.
Thus the extreme point has rank one. Compression gives the common basis
by induction.

For the resulting basis $(u_i)$ set $z_i=D^{1/2}u_i$,
$a_i=\norm{z_i}^2/\tau$ and $v_i=z_i/\sqrt{a_i}$. These data have the
claimed properties.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ann}]
Maintain a list of matrices with the realized rank-one choices in the
past slots and the prescribed second moments in the current and future
slots. At each node use the polynomial \eqref{eq:mcp} of this list.
It is monic of degree $d$, real-rooted for positive semidefinite arguments,
and affine in each argument separately. For completeness, the determinant
in \eqref{eq:mcp} has positive definite imaginary part in its matrix
argument when all variables have positive imaginary parts.
Applying $1-\partial_w$ preserves stability since the logarithmic
derivative in $w$ of a nonconstant univariate slice has negative
imaginary part there. Specialization at zero follows by a limit, and
monicity excludes the zero polynomial. Only terms of degree at most
one in each $w_i$ survive the operations and specialization, giving
the separate affinity in $D_i$. At a leaf all slots have rank at most
one, so the determinant is multi-affine in the $w_i$. The result is
$\det(zI-S)$.

Fix $j$ and let $\alpha$ be the current $j$th largest root. The parent
is the weighted mean of the children. For a threshold $a>\alpha$
away from its roots, some child has the same strict sign as the parent
at $a$. On the segment to this child the value at $a$ keeps that sign,
and the whole segment is real-rooted by separate affinity and positivity
of the matrix arguments. The number of roots above $a$ cannot change.
Letting $a$ decrease to $\alpha$ and using finiteness of the menu gives
a child whose $j$th root is at most $\alpha$. Iteration proves the upper
bound. The choice uses only the known list and the present menu.

For the converse let $\alpha$ now be the initial $j$th root and fix
$a<\alpha$ away from the initial roots. At each node apply
Lemma~\ref{lem:diag} to evaluation at $a$ as an affine functional of
the current slot. A zero slot has just the zero vector as a choice.
Every child has the same nonzero value at $a$ as its parent.
Along every edge the number of roots above $a$ is therefore constant.
Every terminal matrix has at least $j$ eigenvalues above $a$.
This proves the matching lower bound on the value. In fact the
adversary can force $\la_j(S)\ge\alpha$ exactly. Take a sequence of
thresholds increasing to $\alpha$ and a convergent subsequence of
the resulting finite labelled trees. At each nonzero slot of rank $r$
the $r$ weights are bounded below by the least positive eigenvalue of
that slot divided by its trace. Thus the limiting tree is admissible
and eigenvalues are continuous.

Over $\C$ preserve evaluations at thresholds on both sides of $\alpha$.
At the leaves the $j$th eigenvalue then lies between them. The same
compactness argument gives equality on every branch, including when
$\alpha$ is a repeated zero. Finally, when $D=P/q$, the construction of
the lemma gives $q$ orthonormal vectors with weights $1/q$.
\end{proof}

\begin{example}\label{ex:ann}
In dimension two take two copies of $I_2/2$. The polynomial is
$z^2-2z+1/2$, so the announced largest-eigenvalue value is
$1+1/\sqrt{2}$. The adversary can present any orthonormal pair and
then a pair at angles of $45$ degrees to the chosen line. Presenting
the same pair twice allows value one. The distinction persists even
with the same prescribed second moments.
\end{example}

\begin{remark}
The theorem assigns a value separately to each target index.
The equalizing adversary can depend on that index. The proof does
not require an efficient method for computing a general mixed
characteristic polynomial.
\end{remark}

\section{Upper strategies for moving second moments}

We use the Golden--Thompson inequality
$\tr\exp(A+B)\le\tr(\exp(A)\exp(B))$ for Hermitian $A,B$,
as in matrix exponential arguments in \cite{WX,Tropp}.
If an offer admits a choice for which a nonnegative potential does not
increase, choosing such a point gives a prefix guarantee by induction.

\begin{proof}[Upper bound in Theorem~\ref{th:flat}]
Write $p=1/q$. For $\theta>0$ set
$c=\log(1-p+p e^\theta)$. At a step with projection $P$, each offered
$X=vv^*$ is an orthogonal projection supported on $P$. Thus
\[
                 \E\exp(\theta X-cP)=I .
\]
Consequently, by Golden--Thompson the player can keep
$\tr\exp(\theta S_t-c\sum_{i\le t}P_i)\le d$. At any prefix,
$\sum_{i\le t}P_i\pref KI$, so
\[
             j\exp(\theta\la_j(S_t)-cK)\le d .
\]
For $p<a<1$ the maximum of
$\theta a-\log(1-p+p e^\theta)$ is $\KL(a,p)$, attained at
$\theta=\log(a(1-p)/(p(1-a)))$. Take $a=p+x_p(K,L)/K$ in the interior
case. At saturation use $S_t\pref\sum_{i\le t}P_i$.
For $j=d$ use $\tr S_t\le Kd/q$.
\end{proof}

The following observation permits unbounded positive semidefinite offers.
It replaces the exponential moment of a random increment by one linear
minimization.

\begin{lemma}\label{lem:uncapped}
Suppose a finite offer of positive semidefinite matrices has mean $D$
with $\tr D\le1$. Fix $\theta>0$, let $c=e^\theta-1$ and put
\[
 W=\exp(A-cD),\qquad m=\tr(WD),\qquad
 \kappa=\frac{\theta e^\theta}{e^\theta-1}-1 ,
\]
where $A$ is Hermitian. A minimizer of
$\tr((W+\kappa m I)X)$ over the offer satisfies
\[
                \tr\exp(A-cD+\theta X)\le\tr\exp A .
\]
\end{lemma}

\begin{proof}
The assertion is immediate for $D=0$. Otherwise $m>0$.
Let $s=\tr X$. The minimizing inequality gives
$\tr(WX)\le m(1+\kappa(1-s))$ since $\kappa>0$.
For $s\ge0$ the function $g(s)=s/(e^{\theta s}-1)$ with its
continuous extension at zero is convex. Indeed the sign of its
second derivative for $s>0$ is the sign of
$(z-2)e^z+z+2$ at $z=\theta s$, and this expression and its first
derivative vanish at zero while its second derivative is $ze^z$.
The tangent at one gives
\[
                     cg(s)\ge1+\kappa(1-s).
\]
Every eigenvalue of $X$ lies in $[0,s]$. The secant bound for the
exponential yields $e^{\theta X}\pref I+X/g(s)$. It follows that
\[
 \tr\exp(A-cD+\theta X)
 \le\tr(W e^{\theta X})\le\tr W+cm\le\tr e^A .
\]
The last inequality is the tangent bound at zero for the convex
function $u\mapsto\tr\exp(A-cD+ucD)$, whose derivative there is $cm$.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{th:trace}]
Use the lemma with $A=\theta S_{t-1}-c\sum_{i<t}D_i$.
The same eigenvalue argument as above gives
$\theta\la_j(S_t)\le L+cb$. For $L>0$ choose
$\theta=\log(1+x(b,L)/b)$ and use \eqref{eq:poisson}.
For $L=0$ choose an action of trace at most the mean trace each round.
Then $\la_d(S)\le\tr(S)/d\le b$.
\end{proof}

The linear objective in Lemma~\ref{lem:uncapped} uses only the supplied
mean and a matrix exponential of the state. The guarantee concerns
selection from the support. There is no corresponding assertion that
sampling an unbounded offer has an exponential tail.

\subsection{Rational offers}

\begin{proposition}\label{prop:bit}
Suppose the horizon is at most $n$, $1\le b\le n$, and the means and
offers in Theorem~\ref{th:trace} are rational. For rational $0<\delta<1$
there is a deterministic online rule with terminal bound
$\la_j(S)\le b+x(b,L)+\delta$.
For explicit menus the bit cost is polynomial in $n,d$, the input
length and $\log(1/\delta)$. An implicit menu can instead be accessed
by a single exact rational linear minimization per round, given the mean,
with the bit lengths of the returned matrices included in the bound.
\end{proposition}
\begin{proof}
For $j=d$ minimize the trace. Otherwise first fix a positive rational
$\theta$, and use the notation of Lemma~\ref{lem:uncapped}. Suppose a
rational positive definite matrix $W'$ and rational $\kappa'$ satisfy
\[
 (1-\epsilon)W\pref W'\pref(1+\epsilon)W,\qquad
 \kappa\le\kappa'\le(1+\epsilon)\kappa,\qquad 0<\epsilon<1/10.
\]
Minimize with these quantities, replacing $m$ by $\tr(W'D)$.
For the selected action of trace $s$ we have
\[
 \tr(WX)\le m\,\frac{1+\epsilon}{1-\epsilon}
                (1+\kappa'(1-s))
          \le (1+5\epsilon)mcg(s).
\]
For $s>1$ increasing $\kappa$ decreases the affine expression. For
$s\le1$ it increases it by at most a factor $1+\epsilon$.
Thus one step inflates the potential by at most $1+5\epsilon$,
since $cm\le\tr e^A$. Choose rational $\epsilon$ with
$5n\epsilon\le\theta\delta/2$.

We detail the precision needed. The optimizer for the unperturbed
bound solves
\[
  b\big((\theta-1)e^\theta+1\big)=L .
\]
It lies in $[1/(2dn),\,2+\lceil\log_2 d\rceil]$, since $L\ge1/d$
and the left side is the integral of $bte^t$ from zero to $\theta$.
On this interval the derivative of the left side is bounded below
by $1/(2dn)$ and the derivative of $(L+b(e^\theta-1))/\theta$
is bounded in absolute value by a polynomial in $d,n$.
Consequently bisection to polynomially many bits gives a rational
$\theta$ for which the latter expression is within $\delta/2$ of its
minimum. In a comparison whose certified interval contains zero one
can stop once its width divided by the derivative lower bound is below
the required argument error. Scalar exponential and logarithm evaluations
here use polynomial bit cost by Taylor expansion, with the logarithm
argument first reduced by powers of two to $[1,2]$.

Finally $\kappa\ge\theta/2$, by $z\coth z\ge1$ for $z>0$.
This permits the stated one-sided approximation of $\kappa$ and
ensures $s\le1+2/\theta$ for every chosen action.
The exponent defining $W$ has norm bounded by
$B=n(\theta+2+e^\theta-1)$, polynomial in $d,n$. Thus an absolute
operator error $\epsilon e^{-B}$ suffices for the required relative
approximation. Approximate the scalar coefficient in the exponent
to absolute error at most $\epsilon e^{-2B-2}/n$.
The matrix exponential changes in norm by at most $e^{B+1}$ times
the perturbation norm, by integrating its derivative. The remaining
absolute error is attained by a Taylor polynomial of degree
$O(B+\log(1/\epsilon)+1)$, by the factorial tail estimate.
One may use an integer polynomial upper bound for $B$ throughout.
With a common denominator for the rational exponent, the matrix
powers and factorials have polynomial bit length. The two errors
in the terminal eigenvalue estimate sum to at most $\delta$.
\end{proof}

\section{An adversary that retains spectral multiplicities}

We give a finite lemma used in both lower bounds. In one phase the
adversary works in disjoint $q$-dimensional spaces. On each such space
it makes $m$ successive offers with second moment $I_q/q$. The
choices on a space starting at scalar load $aI_q$ produce eigenvalues
$a+z_1,\ldots,a+z_q$, independent of all choices. The essential
point is that only the multiplicities of scalar loads need to be
tracked between phases.

\begin{lemma}[One block]\label{lem:block}
For each $q\ge2$ and integer $m\ge1$ there is such a phase on one
block. Let $Z$ be uniform on the resulting multiset
$\{z_1,\ldots,z_q\}$ of increments. Then
\begin{equation}\label{eq:moments}
 \E Z=m/q,\qquad \operatorname{Var}Z=m(1/q)(1-1/q).
\end{equation}
For $m=1$ one may use a coordinate basis and $Z$ is Bernoulli with
parameter $1/q$. For $q=2$ the two increments are
$(m+\sqrt m)/2$ and $(m-\sqrt m)/2$.
\end{lemma}

\begin{proof}
Use the construction of Srivastava and Trevisan \cite[Section 4]{ST}
with unit weights. In an eigenbasis of the current block sum $B$,
offer unit vectors whose entries all have modulus $q^{-1/2}$, with
second moment $I_q/q$. Over $\C$ take a uniform Fourier basis.
A real Hadamard basis works when available. In every real dimension
one can use the columns of a Sylvester matrix of the smallest power
of two at least $q$, restricted to its first $q$ rows and divided by
$\sqrt q$. Orthogonality of the rows gives the required second moment.
This uses fewer than $2q$ vectors.

For any offered vector $v$ the polynomial $p_B(x)=\det(xI-B)$ satisfies
\[
                p_{B+vv^*}(x)=p_B(x)-p'_B(x)/q.
\]
Indeed the determinant lemma gives the identity off the spectrum,
hence everywhere. Starting with zero, iteration gives the polynomial
$(1-q^{-1}\partial_x)^m x^q$. A scalar initial load translates all
its roots. For the moments, each step increases the trace by one and
the trace of the square by $1+2\tr(B)/q$. The final trace of the
square starting from zero is $m+m(m-1)/q$. This gives
\eqref{eq:moments}, and for two points determines both increments.
\end{proof}

\begin{lemma}[Regrouping]\label{lem:regroup}
Suppose $q\mid d$. Given positive integers $t,m$, the adversary can
use $t$ phases so that the total projection exposure is $mtI_d$.
For every play, simultaneously for every real $a$,
\begin{equation}\label{eq:mass}
 \#\{i:\la_i(S)\ge a\}
 \ \ge\ d\,\Prob\{Z_1+\cdots+Z_t\ge a\}
       -(q-1)\binom{t+q-1}{q},
\end{equation}
where the $Z_i$ are independent copies of the increment in
Lemma~\ref{lem:block}. When $m=1$ the error can be replaced by
$(q-1)t(t+1)/2$. For $m=1$ all offers may use coordinate vectors.
\end{lemma}

\begin{proof}
Keep a collection of active orthonormal eigenvectors of the current
sum. Initially all $d$ directions are active. After $\ell$ phases
give each active direction the count vector
$\nu=(\nu_1,\ldots,\nu_q)$ recording how many times each labelled
increment has appeared. The label separates repeated roots as needed.
The load on a given type is the scalar $\sum_j\nu_j z_j$.
Group the directions of each type into disjoint blocks of $q$.
Retire the fewer than $q$ left over at each type, permanently removing
them from the active collection.

The orthogonal complement of the remaining active span has dimension
divisible by $q$. Divide it arbitrarily into blocks of $q$ and spend
$m$ offers on every such block as well. This keeps the total projection
exposure of the phase exactly $mI_d$. Retired directions need no
particular load. The active span and its complement reduce the
current sum, and the updates during the phase respect this splitting.

On each active block use Lemma~\ref{lem:block}. Choose an eigenbasis
of the resulting block and assign one direction to each of the $q$
labelled successors. Write $n_\ell(\nu)$ for actual active counts
before retirement, and let $M_\ell(\nu)$ be the ideal counts from $d$
independent units of mass, each split evenly among $q$ successors at
every phase. Each successor receives
$\lfloor n_\ell(\nu)/q\rfloor$ from its parent, versus $M_\ell(\nu)/q$
in the ideal process. Hence $n_\ell\le M_\ell$ pointwise, and the total
deficit increases exactly by the number of retirements. At phase $\ell$
there are at most $\binom{\ell+q-1}{q-1}$ types.
Summing from $\ell=0$ to $t-1$ proves \eqref{eq:mass}.
For $m=1$ count only the number of ones. There are then at most
$\ell+1$ types, and a coordinate update labels exactly one winner and
$q-1$ losers. The resulting sum stays diagonal.
\end{proof}

\begin{example}\label{ex:finite}
Let $q=2$, $d=1024$ and $m=25$. After ten phases, one direction
can be forced to receive the larger increment $15$ ten times. In this
case every type count before the last split is even, since the ideal
counts at depth $\ell<10$ are $2^{10-\ell}\binom{\ell}{k}$.
The largest eigenvalue reaches at least $150$ with mean load $125$.
In signed coordinates this is discrepancy at least $50$ with
quadratic variation $250I$. The example uses only planes.
\end{example}

The polynomial loss in \eqref{eq:mass} permits many more than
$\log d$ phases. It is important to merge count vectors at each step.
Keeping separate spaces for each ordered history would require a
dimension exponential in the number of phases.

\section{Sharp thresholds}

We record two elementary tail estimates to specify the uniformity
needed in the proofs. For $0<p<1$ and $0\le k\le K$ integer,
\begin{equation}\label{eq:type}
 \Prob\{\Bin(K,p)=k\}\ge
 \frac{\exp(-K\KL(k/K,p))}{K+1}.
\end{equation}
Indeed $k$ is a mode at parameter $k/K$ and the probability ratio
is the exponential in \eqref{eq:type}, with endpoint cases understood
by continuity.

\begin{lemma}\label{lem:tilt}
Let $L\to\infty$, $t=\lceil L^2\rceil$, and let $Y_1,\ldots,Y_t$
be independent copies of a centered variance-one random variable
supported in $[-C,C]$, with $C$ fixed. Its law may depend on $L$.
For every fixed $0<\eta<1$,
\[
 \log\Prob\left\{\sum_{i=1}^tY_i\ge
                  (1-\eta)\sqrt{2tL}\right\}
       \ge -(1-\eta/2)^2 L-o(L).
\]
\end{lemma}
\begin{proof}
Write $\psi(s)=\log\E e^{sY_1}$. Uniformly near zero,
$\psi(s)=s^2/2+O_C(s^3)$, $\psi'(s)=s+O_C(s^2)$ and
$\psi''(s)=1+O_C(s)$. Tilt the product distribution by
$\exp(s\sum Y_i-t\psi(s))$ with $s=(1-\eta/2)\sqrt{2L/t}$.
Under the tilted law the sum has mean $t\psi'(s)$ and variance
$t\psi''(s)\le2t$. The interval of radius $3\sqrt t$ about this
mean has tilted mass at least $7/9$ and lies above the target for
all sufficiently large $L$. Undoing the tilt on the interval costs
at most $s(t\psi'(s)+3\sqrt t)-t\psi(s)$ in the exponent, equal to
$(1-\eta/2)^2L+o(L)$.
\end{proof}

Throughout the lower bounds, a scalar event of probability at least
$\exp(-(1-\delta)L)$ for a fixed $\delta>0$ contributes at least
$j\exp(\delta L)$ ideal directions. After any loss polynomial in $L$
there are still at least $j$ such directions eventually. This is why
the arguments use $L=\log(d/j)$ even when $j$ grows.

\subsection{Moving subspaces}
\begin{proof}[Lower bound in Theorem~\ref{th:flat}]
At saturation $d\ge j q^K$. On $j q^K$ coordinate directions
group winners from the preceding phase in $q$-tuples and offer the
corresponding basis. Each of $K$ phases leaves one winner per group.
At each phase fill the unused directions with arbitrary disjoint
basis offers, as their number is divisible by $q$. There are at least
$j$ all-time winners. This proves equality at saturation.

Now suppose $K\log q>L$. First let $K\le L^4$ and put $x=x_p(K,L)$.
For fixed $0<\eta<1$ set $k=\lfloor Kp+(1-\eta)x\rfloor$.
We have $x\to\infty$ since
$\KL(a,p)\le(a-p)^2/(p(1-p))$. Thus $k\ge Kp$ eventually.
Convexity gives $K\KL(k/K,p)\le(1-\eta)L$.
Apply \eqref{eq:type} and Lemma~\ref{lem:regroup} with $m=1,t=K$.
The term $\log(K+1)$ is $o(L)$, so at least $j$ eigenvalues reach
$k$. This establishes the required asymptotic lower bound by
letting $\eta$ decrease to zero.

Finally let $K>L^4$. Use $t=\lceil L^2\rceil$ phases of
$m=\lfloor K/t\rfloor$ repetitions. Fill the remaining $K-mt<t$
units of exposure by arbitrary full rounds on disjoint blocks.
These positive updates cannot decrease an ordered eigenvalue.
In Lemma~\ref{lem:block} the variable
\[
                 Y=(Z-mp)/\sqrt{mp(1-p)}
\]
has variance one and is bounded in absolute value by $\sqrt q$, since
each labelled point has mass $1/q$. Lemmas~\ref{lem:tilt}
and~\ref{lem:regroup} give at least $j$ eigenvalues at least
\[
                   tmp+(1-\eta)\sqrt{2tmp(1-p)L}.
\]
Here $K-mt<t=o(\sqrt{KL})$ and $mt/K\to1$. The result follows
from the expansion of \eqref{eq:bin} in the dense regime.
\end{proof}

\subsection{Trace budget}
\begin{proof}[Lower bound in Theorem~\ref{th:trace}]
For $1\le b\le L^4$ use $q=\lceil L^{10}\rceil$,
$d'=q\lfloor d/q\rfloor$, $K=\lfloor qb\rfloor$ and $p=1/q$.
Work first in $d'$ dimensions with the coordinate construction,
$m=1,t=K$. There is no restriction on real Hadamard orders here.
The mean budget used on that subspace is $b'=K/q\le b$.
On completion, top up the unused budget in each coordinate by
deterministic rank-one positive increments of norm at most one.
Zero increments can be omitted. This makes the final total mean $bI_d$.
We have $d'/d\to1$ and all losses in the coordinate construction are
polynomial in $L$.

Let $x=x(b,L)$ and $k=\lfloor b+(1-\eta)x\rfloor$. The equation
\eqref{eq:poisson} implies $x\to\infty$ uniformly for $b\ge1$.
Also $x=O(b+L)$, as is seen by testing $\theta=1$ in the
exponential bound, or by convex duality. Thus $b'\le k<K$
eventually. Write $I_b(y)=y\log(y/b)-y+b$ for $y>0$.
Expanding the second logarithm in the binary relative entropy gives
\[
 \begin{split}
 K\KL(k/K,1/q)
 &=k\log(k/b')+(K-k)\log\frac{K-k}{K-b'}\\
 &= I_b(k)+O\left(\frac{(k+b)^2}{K}+\frac{k+1}{q}\right)
 \le (1-\eta)L+o(1).
 \end{split}
\]
Indeed $b-b'<1/q$, $b\ge1$, and $k+b=O(L^4)$.
The inequality uses convexity of $I_b$ between $b$ and $b+x$.
Equations \eqref{eq:type} and \eqref{eq:mass} now force at least
$j$ eigenvalues at least $k$.

For $b>L^4$ fix any power of two $q\ge2$. Take $d'$ and $K$ as
above, using the real Hadamard construction in dimension $d'$.
Apply Theorem~\ref{th:flat} with $\log(d'/j)=L+o(1)$ and again
top up the budget. Since $b-b'<1/q$, the excess over $b$ is at least
\[
                  (1-o(1))\sqrt{2b(1-1/q)L}.
\]
Here $x(b,L)\sim\sqrt{2bL}$ by expansion of \eqref{eq:poisson}.
Taking the lower limit first and then $q\to\infty$ proves the claim.
The two ranges cover every sequence of budgets.
\end{proof}

\section{How many disclosures are needed?}\label{sec:batch}

In this section all actions are rank one, $\tr D_i\le1$, and
$\sum D_i\pref b I_d$. The adversary may use at most $R$ nonempty
batches. At the beginning of a batch it must reveal its entire list
of second moments. Offers are still made one at a time, and their
supports may depend on all choices, even within a batch.
Denote by $V^{[R]}(d,b,j)$ the value of $\la_j(S)-b$.
The next result interpolates between a single announcement and
unrestricted adaptation.

\begin{theorem}\label{th:batches}
Let $b\ge1$, $R\ge1$ an integer, and $L=\log(d/j)$. Put
\[
                 U_R=\min\{R+2\sqrt{bR},\,x(b,L)\}.
\]
Then $V^{[R]}(d,b,j)\le U_R$.
As $L\to\infty$,
\[
                 V^{[R]}(d,b,j)=(1+o(1))U_R
\]
whenever at least one of the following conditions holds.
\begin{enumerate}
\item $R=o(L)$,
\item $b=o(L)$,
\item $R/L\to\infty$.
\end{enumerate}
In the first regime, if $b/R$ is bounded below by a positive constant,
the first term gives the asymptotic value. In the third regime the
second term gives the asymptotic value.
All the lower bounds allow real actions of norm at most one and
total mean exactly $bI_d$.
\end{theorem}

For example, for one disclosure and fixed $b$ the worst excess tends to
$1+2\sqrt b$, simultaneously covering every choice of target sequence
$j=o(d)$ in the sense of separate minimax values. For $b=1$ the number
of disclosures needed to obtain the unrestricted leading order with
its sharp constant is asymptotic to $L/\log L$.

\subsection{An affine bound on one batch}

\begin{lemma}\label{lem:affine}
For a disclosed list of second moments of trace at most one, put
$M=\sum_iD_i$. For any $c>1$ the player can achieve
\[
                    S_{\rm batch}\pref c M+\frac{c}{c-1} I .
\]
\end{lemma}
\begin{proof}
We spell out the application of the barrier shift in
\cite[Lemmas 5.9--5.10]{MSS}. For a real stable polynomial $p$,
call $z$ above its roots if $p(z+y)>0$ for all $y\ge0$ coordinatewise.
Write $\Phi_p^i=\partial_i p/p$. If $z$ is above the roots and
$\Phi_p^i(z)\le1-1/c$, the point $z+c e_i$ is above the roots of
$(1-\partial_i)p$, and all the barriers there are at most their old
values at $z$.

Start with $\det(xI+\sum_i z_iD_i)$ at $(x,z)=(c/(c-1),0)$.
Every $z_i$ barrier equals $\tr(D_i)/x\le1-1/c$. Shift once for
each $i$. The resulting univariate polynomial with all $z_i=c$
has largest root at most $c/(c-1)$. This is the mixed polynomial
with the extra fixed term $cM$ in the determinant. Hold that term
fixed when replacing each slot by a chosen rank-one action.
The selection proof of Theorem~\ref{th:ann} is unchanged by a fixed
Hermitian term, since it does not affect the imaginary part.
The terminal determinant is $\det(xI+cM-S_{\rm batch})$.
\end{proof}

Summing the affine bounds and setting $c=1+\sqrt{R/b}$ proves the
first upper bound of Theorem~\ref{th:batches}. Ignoring the extra
information and using Theorem~\ref{th:trace} gives the second.

\subsection{Equal loads in large blocks}
The roots in Lemma~\ref{lem:block} have a useful elementary edge bound.
We include it to control aspect ratios that may vary with dimension.

\begin{lemma}\label{lem:edge}
If $q,m\to\infty$, the largest increment in Lemma~\ref{lem:block}
is at least
\[
                m/q+(1-o(1))(1+2\sqrt{m/q}).
\]
The error is uniform as $\min(m,q)\to\infty$.
\end{lemma}
\begin{proof}
Set $a=\min(m,q)$, $s=\max(m,q)$ and $h=s-a$. After removal of zero
roots and multiplication of the roots by $q$, the polynomial is
\[
 P_a(y)=\sum_{k=0}^a(-1)^k\binom ak
                   s(s-1)\cdots(s-k+1)y^{a-k}.
\]
This follows by expanding the differential operator in the block lemma.
For fixed $h$, let $P_i$ have the same formula with $a=i,s=i+h$.
Comparison of coefficients gives $P_0=1$, $P_1=y-1-h$ and
\[
 P_i=(y-2i+1-h)P_{i-1}-(i-1)(i-1+h)P_{i-2}.
\]
These are leading principal characteristic polynomials of the Jacobi
matrix with diagonal $2i-1+h$ and entries $\sqrt{i(i+h)}$
in positions $(i,i+1)$ and $(i+1,i)$. Test the normalized indicator
of the last $\ell=\lfloor\sqrt a\rfloor$ coordinates. The largest
eigenvalue is at least
\[
             a+s-2\ell+1+
             2(1-1/\ell)\sqrt{(a-\ell)(s-\ell)}.
\]
Divide by $q$ and use $\ell/q\to0$, $\ell/a\to0$.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{th:batches}]
In all constructions the adversary may add deterministic top-ups
within a batch. Whenever the positive semidefinite top-up matrix is
known at the start of that batch, its eigendecomposition, splitting
large eigenvalues into pieces of size at most one, gives legal
rank-one offers with known moments.

\emph{Few disclosures and $b/R$ bounded below.}
Choose a power of two $q$ maximal subject to $q^R\le d/j$.
Then $q\to\infty$ since $R=o(L)$. Set $h=b/R$ and
$m=\lfloor qh\rfloor$. Start with $j q^R$ active directions.
In each batch group the active directions into $q$-tuples and
use $m$ repetitions per tuple as in Lemma~\ref{lem:block}.
All second moments are known at the start of the batch, since
the rotation changes only the offered basis inside a fixed block.
Keep one leading eigenvector of each block active for the next batch.
Top up the active blocks by $(h-m/q)I$ and the unused space by
$hI$, referring here to the spaces at the start of the batch.
Thus each batch has total mean $hI_d$ and the chosen directions
begin the next batch at a common scalar load.
By Lemma~\ref{lem:edge}, at least $j$ directions end at load at least
\[
                     b+(1-o(1))R(1+2\sqrt h).
\]
The relative error is uniform because $m\to\infty$ and
$m/q=h+O(1/q)$.

\emph{Small budget relative to both $L$ and $R$.}
Suppose $b=o(L)$ and $b=o(R)$. In this range
$x=x(b,L)\sim L/\log(L/b)$ and $x/b\to\infty$, by
\eqref{eq:poisson}. Fix $0<\eta<1$ and put
$t=\lfloor(1-\eta)\min\{R,x\}\rfloor$, $q=\lceil t/b\rceil$.
We have $q\to\infty$ and
\[
       t\log q\le (1-\eta)x\log(1+x/b)\le L
\]
eventually. Start with $j q^t$ active coordinate directions.
In each of $t$ batches, group active directions into $q$-tuples
and keep one chosen winner per group. In each batch spend mean
$I/q$ also on the inactive complement by deterministic top-ups.
Add the remaining uniform budget $(b-t/q)I$ in the last batch.
There are at least $j$ eigenvalues at least $t$. Since
$b=o(\min\{R,x\})$ and $R+2\sqrt{bR}\sim R$, letting $\eta$
decrease to zero proves the asserted bound. These two arguments
cover the first two regimes by passing to subsequences of $b/R$.

\emph{Many disclosures.}
If $b=o(L)$ the previous argument applies. If $b/L$ stays in
a compact subinterval of $(0,\infty)$, take a fixed power of two $q$
and $K=\lfloor qb\rfloor$. There are eventually at least $K$
batches. Use the coordinate construction with one batch per exposure
on $d'=q\lfloor d/q\rfloor$ directions and deterministic top-ups.
For clarity, along a subsequence with $b/L\to\beta\in(0,\infty)$,
the Poisson excess divided by $b$ tends to the unique $u>0$ with
$(1+u)\log(1+u)-u=1/\beta$. For every $0<v<u$ and sufficiently
large fixed $q$,
\[
             q\KL((1+v)/q,1/q)<1/\beta ,
\]
by convergence of the left side to $(1+v)\log(1+v)-v$.
The coordinate lower bound \eqref{eq:type} at
$\lfloor(1+v)K/q\rfloor$ therefore gives excess at least
$vb-O(1)$. Let $v$ tend to $u$.

If $b/L\to\infty$, fix a power of two $q$ and take
\[
           t=\left\lfloor\min\{L^2,\sqrt{L\min(b,R)}\}\right\rfloor,
           \qquad m=\lfloor qb/t\rfloor.
\]
Now $L=o(t)$, $t=o(b)$ and $t\le R$. Each phase of the regrouping
construction uses one batch on $d'$ directions. Its projections are
known at the start of the phase. Top up the budget to $(b/t)I_d$
in every batch. The tilt proof of Lemma~\ref{lem:tilt} uses only
$L=o(t)$, and the retirement loss remains polynomial in $L$.
Thus the excess is at least $(1-o(1))\sqrt{2b(1-1/q)L}$. Taking
the lower limit and then $q\to\infty$ proves the final case.
\end{proof}

This leaves open the transition when $R$ is comparable to $L$ and
$b/L$ stays bounded away from zero. The two upper bounds use different
information about the stream. Equality with their minimum in that
transition does not follow from the arguments here.

\begin{proposition}[A bound throughout the transition]\label{prop:transition}
If $L\ge\log2$ and $b\ge1$, then $V^{[R]}(d,b,j)\ge U_R/8$.
\end{proposition}
\begin{proof}
Take $t=\min\{R,\lfloor L/\log2\rfloor\}$. First suppose $b\ge t$.
Use $t$ batches of binary winner selection on $j2^t$ directions.
Within each active pair use $m=\lceil 2b/t\rceil$ repetitions of
Lemma~\ref{lem:block}, scaling outer products by $2b/(tm)\le1$.
Keep a leading direction in each pair and top up inactive directions
to mean exposure $b/t$ in each batch. The excess is $b/\sqrt m$,
at least $\sqrt{bt/3}$. If $t=R$, then $U_R\le3\sqrt{bt}$.
Otherwise $L<2t\log2$ and
$x(b,L)\le\sqrt{2bL}+2L/3<3\sqrt{bt}$. The latter bound follows
from $e^\theta-1-\theta\le\theta^2/(2(1-\theta/3))$ on $[0,3)$,
by taking $\theta=x/(b+x/3)$ in the dual rate function.

If $b<t$, write $x=x(b,L)$ and take
$s=\min\{t,\max(1,\lfloor x/2\rfloor)\}$,
$q=\max(2,\lceil s/b\rceil)$. Then $s\log q\le L$. For $q=2$
this follows from $s\le t$, and otherwise from $s\le x/2$ and
\[
            (b+x)\log(1+x/b)-x\ge(x/2)\log(1+x/b),
\]
which follows by differentiation. The coordinate winner construction
with top-ups from the preceding proof gives excess $s(1-1/q)\ge s/2$.
We have $s\ge\min(t,x/4)$ and $U_R\le4t$. If $t=R$ use the first
bound, and otherwise use $x\le(e-1)b+L<4t$.
\end{proof}

\section{Signing, commutation, and matrix rows}

\subsection{Quadratic variation and online signing}
\begin{proof}[Proof of Theorem~\ref{th:sign}]
For chosen signs write $B_t=\sum_{i\le t}\varepsilon_i A_i$ and
$Q_t=\sum_{i\le t}A_i^2$. Fix $\theta>0$. Use the potential
\[
            \sum_{\sigma=\pm1}
            \tr\exp(\sigma\theta B_t-\theta^2 Q_t/2).
\]
Averaging over either sign of a new matrix $A$ gives
$\cosh(\theta A)\exp(-\theta^2A^2/2)\pref I$
for the exponential of the increment, by scalar functional calculus.
Golden--Thompson gives a sign keeping the potential at most $2d$.
Since $Q_t\pref I$, this yields
$\norm{B_t}\le\log(2d)/\theta+\theta/2$.
Take $\theta=\sqrt{2\log(2d)}$.

For the lower bound work in the largest even dimension $d'\le d$.
Take the binary construction of Theorem~\ref{th:flat} for $j=1$
with $K/\log d\to\infty$. Replace each pair $(u,v)$ by
\[
       A=(uu^*-vv^*)/\sqrt K,\qquad A^2=P/K .
\]
A sign selects exactly one of the two directions. The final signed
matrix on the active space is $(2S-KI)/\sqrt K$ and the quadratic
variation is exactly the identity there. The lower bound follows
from $x_{1/2}(K,\log d')\sim\sqrt{K\log d'/2}$.
We may take $K$ as large as desired.
\end{proof}

In particular, if $j=o(d)$, using just one exponential in the signing
proof gives an upper bound $\sqrt{2\log(d/j)}$ for the $j$th eigenvalue,
and the same construction gives a matching leading term. To handle
an odd ambient dimension one may avoid any issue with a zero padding
eigenvalue by applying the lower bound to a positive threshold on the
even-dimensional subspace.

For comparison, on every realized binary stream an offline choice
achieves a dimension-free \emph{two-sided} bound. Independently for
each fixed pair in that stream take a uniform choice of $(u,\pm v)$
or $(v,\pm u)$ in the orthogonal direct sum of two copies of the space.
These vectors have squared norm two and total second moment $(K/2)I$
in dimension $2d$. The mixed-root bound and interlacing selection
of \cite{MSS} give a realization with upper eigenvalue at most
$(\sqrt{K/2}+\sqrt 2)^2$. Looking at the two principal blocks bounds
both $S$ and $KI-S$ above by this number times the identity.
The signed sum after normalization by $\sqrt K$ has norm at most
$4+4/\sqrt K$. This comparison is existential and uses the whole
realized sequence.

\subsection{A commuting restriction}

Small rank alone leaves the online signing bound sharp. The following
restriction has a different effect at large budgets.

\begin{proposition}\label{prop:commute}
Suppose each offer is a uniform orthonormal $q$-tuple and all
offered rank-one projections, over all times on a play, commute.
There is an online choice such that at every prefix
\[
           \norm{S_t-\textstyle\sum_{i\le t}P_i/q}\le(d-1)/2 .
\]
In particular, with $q=2$ the corresponding unscaled signed
differences have norm at most $d-1$, independently of $K$.
\end{proposition}
\begin{proof}
Work in a common eigenbasis. Each new offer concerns $q$ distinct
coordinates. Their current discrepancies can be read on the offered
directions themselves, so a future eigenbasis is unnecessary.
Give the unit increment to a least discrepant one and subtract $1/q$
from each of the $q$ discrepancies. The total stays zero.

Let $H_k$ be the sum of the $k$ largest discrepancies and
$F_k=k(d-k)/2$. We claim $H_k\le F_k$ for all $k$, initially true.
If the claim fails after an update, choose the smallest $k$ maximizing
the positive difference $H'_k-F_k$. Necessarily $0<k<d$.
A maximizing set of $k$ updated coordinates gained positive mass,
so it contains the winner and omits at least one other offered
coordinate. The winner was no larger than that coordinate before
the update. Thus the gap between the $k$th and $(k+1)$st entries
after the update is at most one. In other words
\[
 2H'_k-H'_{k-1}-H'_{k+1}\le1=2F_k-F_{k-1}-F_{k+1}.
\]
This contradicts the choice of the smallest maximizer. Apply the
claim at $k=1$ and $k=d-1$.
\end{proof}

For the binary game one can see the source of the opposite behavior
without characteristic polynomials. On a two-dimensional block write
the current traceless real symmetric part as
$\left(\begin{smallmatrix}a&b\\b&-a\end{smallmatrix}\right)$.
Choose a traceless involution whose coefficient vector is a unit vector
perpendicular to $(a,b)$. Either sign increases $a^2+b^2$ by one.
Thus $m$ successive signs split a scalar load into two signed loads at
distance $\sqrt m$ from the original. Regrouping equal loads transports
these fluctuations across scales.

\subsection{What can be inferred from conditional row moments?}

Here is a consequence for choosing the rows of a rectangular matrix.
It distinguishes a worst-case bound from a bound for a particular
arithmetic family of choices.

\begin{corollary}\label{cor:rows}
Suppose $V=(v_{ij})$ is a prescribed nonnegative $m\times d$ matrix.
At row $i$ an adversary supplies a finite distribution on real row
vectors with second moment $\diag(v_{i1},\ldots,v_{id})$, possibly
depending on earlier selected rows. The player picks a row from the
support, obtaining a matrix $W$ at the end.
The minimax value of $\norm{W}$ is the largest zero of
\[
           \sum_{M}(-1)^{|M|} t^{m+d-2|M|}
                    \prod_{(i,j)\in M} v_{ij},
\]
where $M$ runs over matchings of the row-column bipartite graph.
The value is unchanged if the offered distributions must be centered.
\end{corollary}
\begin{proof}
The Gram matrix $W^*W$ is the sum of the chosen outer products.
For diagonal moments the determinant in \eqref{eq:mcp} factors
over the $d$ coordinates. Applying the differential operators
picks sets of distinct row indices and distinct coordinate indices.
Consequently the displayed matching polynomial is
$t^{m-d}\mcp[D_1,\ldots,D_m](t^2)$, with any negative power
cancelled by zero roots. Its nonzero roots occur in opposite pairs.
Theorem~\ref{th:ann} gives the assertion by taking square roots, including the zero case.
The adversary may symmetrize each menu by adding the negatives
with half weights. All relevant outer products are unchanged.
\end{proof}

Thus even when only the second moments are fixed, the largest matching
root is the exact worst-case price of choosing the rows. A particular
constraint such as membership in a specified translate can make the
set of admissible menus strictly smaller. The corollary gives no lower
bound for that narrower game.

\input{frames}
\input{paired}
\input{upper}

\begin{proof}[Proof of Theorem~\ref{th:frame}]
Proposition~\ref{prop:certified} gives the uniform lower bound.
For the upper bound apply Theorem~\ref{th:sign} to the projections
scaled by $1/\sqrt N$. Positivity also gives the bound $N$.
Propositions~\ref{prop:paired} and~\ref{prop:upper} give the dense
bounds. Since $\log(2d)/\log d\to1$, the normalization is the same
for all the dense statements.
\end{proof}

\begin{corollary}\label{cor:weaver}
For online signing with $\sum_i A_i^2=I_d$, real positive rank-one
inputs already force $(1/\sqrt2-o(1))\sqrt{2\log d}$ at termination,
even with equal arbitrarily small norms. Equivalently, for vectors
with $\sum_i v_iv_i^*=I_d$ and $\norm{v_i}^2=1/N$, an irrevocable
two-way partition can be forced to have deviation from $I_d/2$
at least $(1/(2\sqrt2)-o(1))\sqrt{2\log d/N}$ when $N/\log d\to\infty$.
\end{corollary}
\begin{proof}
Use $A_i=w_iw_i^*/\sqrt N$ and $v_i=w_i/\sqrt N$, respectively.
The partition deviation is half the norm of the signed sum of
the normalized outer products.
\end{proof}

\input{balanced}
\input{limits}
\input{verification}

\section{Questions}

Three questions arise from these results. First, determine the leading constant for
$R\asymp\log(d/j)$ when $b$ is also at least of this order.
Second, can the announced upper strategy be implemented efficiently
for a broad class of noncommuting moment lists? The polynomial
description alone gives no such implementation. Third, determine the sharp constant
for adaptive equal-norm tight frames when $N/\log d\to\infty$.
Theorem~\ref{th:frame} places it between $1/\sqrt2$ and $c_*$ if a
limit exists. Can a strategy use the mixed block discarded by the two
compressions? On the upper side, one can ask whether the overlap estimate
can be charged to the unsigned mass already used on the same subspaces.
Theorem~\ref{th:balanced} shows that any improvement of the lower
constant requires macroscopic anisotropy of some unsigned prefixes
on some plays. The transition at $W$ of order $\sqrt{N\log d}$ is
also open.

\subsection*{Finite checks}
The accompanying scripts in \texttt{anc/checks/} check the block
recurrence, finite regrouping counts, the two-dimensional update, the
four-vector encoding, and a completion example with fractional deficits
(\texttt{verify.py}); test the signed polynomial calculation and
spectral estimates on finite examples (\texttt{verify\_bounds.py}); and
check a finite change of measure with merged paths, retirement, and
stopping (\texttt{verify\_prefix.py}), with reference outputs in
\texttt{anc/reproduction/}. These checks are independent of the
analytic proofs.

\subsection*{Disclosure on AI use}
OpenAI Codex was used substantially in formulating the games, deriving
and checking arguments, locating related work, drafting this text, and
preparing the formal proofs and ancillary verification code. The author
assumes responsibility for all mathematical claims and errors in this
manuscript.

\end{document}

%% file: frames.tex
\section{Completion and a certified lower bound}\label{sec:frames}

We give two constructions for Theorem~\ref{th:frame}. The first has
a short proof with explicit finite estimates. Its lower bounds,
including the dense constant $1/2$, have Lean certificates. The
second increases this constant by separating two eigenbases.
Throughout, put $M=\norm{\sum_i\varepsilon_i w_iw_i^*}$ at termination.
A construction in smaller dimension extends to the required dimension
by appending $N$ copies of each unused coordinate vector. Compression
shows that this padding cannot reduce the norm.

\subsection{Completing a partial frame}
The useful quantity is the missing unsigned mass along one test
direction. The deficit can be large in all discarded directions.

\begin{lemma}[Directional completion]\label{lem:complete}
Let $N\ge8$ be an integer. A list of unit vectors in $\R^n$ with
unsigned sum $G\pref NI$ can be completed, after embedding in the
first summand of $\R^n\oplus\R^n$, to a unit-norm tight frame of
redundancy $N$. There is one completion such that, for every signing
of the whole list and every unit $z\in\R^n$, the old signed sum $C$
satisfies
\begin{equation}\label{eq:direction}
       |z^*Cz|\le M+\frac{M+4}{N-4}\,z^*(NI-G)z .
\end{equation}
In particular, for $G\succeq(N-h)I$ and $\rho=h/(N-4)$,
\begin{equation}\label{eq:complete}
                   M\ge\frac{\norm C-4\rho}{1+\rho}.
\end{equation}
\end{lemma}
\begin{proof}
Diagonalize $NI-G$ with eigenvalues $r_i$ and eigenvectors $u_i$.
Use a fresh orthonormal basis $e_i$ of the second space. Set
\[
 n_i=2\lfloor(N+r_i)/2\rfloor-2,\qquad a_i=n_i-r_i,\qquad s_i=N-a_i.
\]
Then $a_i>N-4$ and $2\le s_i<4$. Append $n_i/2$ copies of each row
\[
       \sqrt{r_i/n_i}\,u_i\ \oplus\ \big(\pm\sqrt{a_i/n_i}\,e_i\big).
\]
These are unit vectors. Their mixed blocks cancel in the unsigned
sum. The remaining diagonal deficit $s_i$ in the second space has
integral total mass, by taking traces.

Here is a direct decomposition into unit projections. Keep at most
one positive entry below two, and process that entry first whenever
it exists. For mass at least one, subtract a unit coordinate. For
$0<s<1$ on axis $i$, some other axis $j$ has mass at least two, by
integrality and the invariant. Subtract the projections onto
$\sqrt{s/2}\,e_i\pm\sqrt{(2-s)/2}\,e_j$. The invariant persists and
the integral mass decreases by one or two at every step.

The auxiliary-only rows contribute at most $s_i<4$ in absolute
value on $e_i$. The first group of added rows therefore contributes
at most $M+4$ there. Its signed contribution on $u_i$ is exactly
$r_i/a_i$ times its contribution on $e_i$, even with arbitrary signs
on repeated rows. Its old-space compression is diagonal in the
$u_i$ basis. Summing with weights $|u_i^*z|^2$ gives
\eqref{eq:direction}. Testing on an eigenvector of $C$ of maximum
absolute eigenvalue proves~\eqref{eq:complete}.
\end{proof}

\subsection{One plane and two copies}
Work in $E\oplus E$ for $E=\R^{\lfloor d/4\rfloor}$. For the signed
sum $C$ on this space put $\mathcal D(C)=2(C_{11}-C_{22})$.
If $x^*\mathcal D(C)x\ge D$ at a unit $x$, one of $(x,0),(0,x)$
has absolute signed load at least $D/4$. We will keep both
directions nearly full in the dense regime.

\begin{lemma}[Plane game]\label{lem:encode}
Let $P$ project onto a fixed plane in $E$ and $Q=P\oplus P$.
In $m$ moves one can force, for some final orthonormal basis $p,q$
of that plane,
\[
 \mathcal D(C)=\sqrt m(pp^*-qq^*),\qquad
        (m/4-2\sqrt m)Q\pref G\pref(m/4+2\sqrt m)Q .
\]
Here $C,G$ count only the moves in the block. Always $G\pref mQ$.
\end{lemma}
\begin{proof}
After $j$ steps, let $u,v$ be the two bisectors of a current
orthonormal eigenbasis of $\mathcal D(C)$ in the plane. Start with any
basis. Choose one unit vector from
\[
   (u,v)/\sqrt2,\quad(u,-v)/\sqrt2,\quad(v,u)/\sqrt2,\quad(v,-u)/\sqrt2 .
\]
The ordering and reply determine a sign $s$ multiplying
$uu^*-vv^*$. In the old eigenbasis the new matrix is
$\bigl(\begin{smallmatrix}\sqrt j&s\\s&-\sqrt j\end{smallmatrix}\bigr)$.
Its eigenvalues are $\pm\sqrt{j+1}$.

To choose the row before the reply, let $R_j=G_j-jQ/4$.
The four candidate projections $Y$ average to $Q/4$. Choose one with
$\tr R_j(Y-Q/4)\le0$. Then $\norm{R_{j+1}}_{\rm F}^2
\le\norm{R_j}_{\rm F}^2+4$. All updates are supported on $Q$,
which proves the asserted bounds.
\end{proof}

\subsection{A uniform finite estimate}
\begin{proposition}\label{prop:certified}
For $N\ge1$ and $d\ge8$,
\[
        F(d,N)\ge \frac{1}{324}\min\{N,\sqrt{N\log d}\}.
\]
For $N\ge8$, $tm\le N$ and $4\cdot2^t\le d$ one also has
\begin{equation}\label{eq:tourney}
       F(d,N)\ge \frac{t\sqrt m/4-4\rho}{1+\rho},
                \qquad \rho=\frac{N}{N-4}.
\end{equation}
\end{proposition}
\begin{proof}
Run a binary tournament on $2^t$ coordinate directions. At a leaf
retain that direction. At each internal node run Lemma~\ref{lem:encode}
on the two child survivors and retain the positive eigenvector.
For a subtree of depth $j$ and coordinate projection $P$, its survivor
$u$ satisfies
\[
 G\pref jm(P\oplus P),\qquad
 \mathcal D(C)\succeq\sqrt m\big((j+1)uu^*-P\big).
\]
Indeed, the two child survivors span the plane of the new eigenvectors
$p,q$. Adding the child inequalities and the plane increment at a
parent of depth $j+1$ gives
$\sqrt m((j+2)pp^*+jqq^*-P)$ as a lower bound. Drop the positive
term with $q$. The unsigned inequality follows by addition on
orthogonal subtrees. Thus the root witnesses signed norm at least
$t\sqrt m/4$. Apply~\eqref{eq:complete} with $h=N$ and pad.

For the explicit constant the same induction may use just the row
$(u,v)/\sqrt2$ at each bisector step. This is the version in the
first certificate. Put $A=\min(N,\sqrt{N\log d})$. For $N\ge8$ take
$t=\min(N,\lfloor\log_2\lfloor d/4\rfloor\rfloor)$ and
$m=\lfloor N/t\rfloor$. If $t=N$ then $m=1$. Otherwise
$\log d\le4t$ and $N\le2tm$. Hence $A\le3t\sqrt m$.
Since $\rho\le2$,~\eqref{eq:tourney} gives $M\ge A/36-8/3$.

For all $N$ a three-dimensional construction gives $M\ge1/3$.
Let $k$ be the largest odd integer at most $N$ and $w=N/(3k)$.
Take three planar unit vectors at mutual angles of $120$ degrees.
Scale their planar parts by $\sqrt{1-w}$ and add the same axial
coordinate $\sqrt w$. Use $k$ copies of this lifted triple and $N-k$
copies of the original triple. The axial load is $3kw=N$, and
each planar load is $3(k(1-w)+N-k)/2=N$. The cross terms vanish.
The signed axial load is an odd integer times $w\ge1/3$.
Use this bound for $A\le108$ and the previous estimate for $A>108$.
\end{proof}

\subsection{An exact score class}
Let $t\ge1$, $0\le k\le t$, $a=2^t$, $b=\binom tk$, $q=a/b$ and
$g=2k-t$. Put $\ell=m/4-2\sqrt m$ and $h=m/4+2\sqrt m$.
For $\ell\ge0$, $rth\le N$, $N\ge8$ and
\[
       (1+K)q^r\le\lfloor d/4\rfloor+K,\qquad K\ge a/(q-1),
\]
we claim the finite estimate
\begin{equation}\label{eq:class}
       F(d,N)\ge\frac{rg\sqrt m/4}{1+(N-rt\ell)/(N-4)}-4 .
\end{equation}
To see this, start with $an$ orthonormal input directions of projection
$P$. Pair them and invoke the plane game on each pair. Recurse on the
two orthogonal lists of positive and negative successors, with $t-1$
levels and required positive counts $k-1$ and $k$, respectively.
Discard an impossible class. At depth zero retain all inputs for
count zero. Pascal's identity gives exactly $bn$ survivors, of
projection $U$. The stage satisfies
\[
 \mathcal D(C)\succeq\sqrt m(2kU-tP),\qquad
        t\ell(U\oplus U)\pref G\pref th(P\oplus P).
\]
Indeed, if the two first-step projections are $P_+,P_-$ and their
survivors are $U_+,U_-$, adding the child bounds in units of $\sqrt m$
gives $2kU-tP+2(P_+-U_+)$ for $k\ge1$. For $k=0$ only the negative
child is needed. The unsigned bounds add on orthogonal pieces.

With $l$ available directions use $n=\lfloor l/a\rfloor$. The retained
number $l'=b\lfloor l/a\rfloor$ satisfies $l+K\le q(l'+K)$, so $r$
stages leave at least one survivor. Its two copies each have unsigned
load at least $rt\ell$, and the sum of the signed differences there
is at least $rg\sqrt m$. Apply~\eqref{eq:direction} to the better copy
and use $G\pref rthI$ to obtain~\eqref{eq:class}.

\begin{proposition}[Certified dense lower bound]\label{prop:half}
For each $\varepsilon>0$, there exist finite $A,B$ such that
$\log d\ge A$ and $N\ge B\log d$ imply
\[
 F(d,N)\ge(1/2-\varepsilon)\sqrt{2N\log d}.
\]
\end{proposition}
\begin{proof}
Fix $0<\eta<1$. There are fixed $t,k$ with $g>0$ and
$g^2\ge2\eta t\log q$. Indeed take $x=(1-\eta)/4$.
Since $\cosh x-1=(e^x-1)^2e^{-x}/2\ge(1-x)x^2/2$ and
$\log(1+y)\ge y/(1+y)$ for $y\ge0$, we have
$\log\cosh x\ge(1-2x)x^2/2$. Take $t$ large enough that
$\log(t+1)\le tx^3$. A largest term of $(e^x+e^{-x})^t$ gives
\[
 xg\ge\log q+t\log\cosh x-\log(t+1)\ge\log q+\eta t x^2/2.
\]
Completing the square proves the claim.

Write $L=\log d$, $S=\sqrt{2NL}$ and choose
$r=\lfloor\eta L/\log q\rfloor$, $m=\lfloor4\eta N/(rt)\rfloor$.
For large $L$ the capacity condition holds and $r\log q\ge\eta^2 L$.
For large $N/L$, $rtm\ge4\eta^2 N$ and $8/\sqrt m\le1-\eta$.
Thus $rth\le(2-\eta)\eta N\le N$ and $rt\ell\ge\eta^3 N$.
In~\eqref{eq:class} the numerator before division is at least
$\eta^{5/2}S/2$, while $(N-rt\ell)/(N-4)\le2(1-\eta^3)$.
For $4\le(1-\eta)S$ this gives $M\ge(1/2-6(1-\eta))S$.
Take $1-\eta=\min(\varepsilon/6,1/2)$. Explicit sufficient thresholds
are given in Section~\ref{sec:certificates}.
\end{proof}

%% file: paired.tex
\section{Oppositely ordered compressions}\label{sec:paired}

The plane game tracks a difference in a common basis. We now choose
a separate eigenbasis in each copy and match the resulting eigenvalues
in opposite orders. This permits blocks of arbitrarily large fixed
dimension. A common translation can be much larger than the spacing
of the eigenvalues. It cancels from the score, but must still be
controlled when groups are formed.

\begin{proposition}\label{prop:paired}
Along every sequence with $d\to\infty$ and $N/\log d\to\infty$,
\[
       \liminf \frac{F(d,N)}{\sqrt{2N\log d}}\ \ge\ \frac1{\sqrt2}.
\]
\end{proposition}

\subsection{A signed polynomial identity}
Fix $s\ge2$. In $\R^s$ start at zero and add $\sigma_i u_i u_i^*$,
where $u_i$ has all coordinates of modulus $1/\sqrt s$ in a current
orthonormal eigenbasis and $\sigma_i\in\{-1,1\}$. Write
$D=\partial_z$ and $a_m=\sum_{i=1}^m\sigma_i$.

\begin{lemma}\label{lem:signedroots}
The final characteristic polynomial is
$\prod_i(1-\sigma_iD/s)z^s$. Its roots in decreasing order are
\[
    \frac{a_m}{s}+\frac{\sqrt m}{s}\big(h_j+o_s(1)\big),
       \qquad 1\le j\le s ,
\]
uniformly in the signs as $m\to\infty$. The $h_j$ are the decreasing
roots of $\exp(-D^2/2)z^s$. They satisfy $h_j=-h_{s+1-j}$ and
$s^{-1}\sum_j h_j^2=s-1$.
\end{lemma}
\begin{proof}
The determinant lemma gives the update, including at multiple roots
by polynomial identity. Substitution of
$(a_m+\sqrt m\,z)/s$ and normalization to a monic polynomial give
\[
 \exp(a_m D/\sqrt m)\prod_i(1-\sigma_iD/\sqrt m)z^s .
\]
In the truncated algebra $\R[D]/(D^{s+1})$ the logarithm of the
operator is $-D^2/2+O_s(m^{-1/2})$ coefficientwise, uniformly.
The first-order terms cancel, and each term of order $l\ge3$
is bounded by $m^{1-l/2}/l$. Continuity of ordered real roots
proves the assertion. Parity gives symmetry, and the coefficient
of $z^{s-2}$ is $-s(s-1)/2$.
\end{proof}

\subsection{One group}
Use two orthogonal copies of $\R^{\lfloor d/4\rfloor}$.
An active pair consists of a unit direction in each copy. At a
stage boundary the active directions in either copy are orthonormal
and diagonalize the compression of the current signed sum to their
span. A pair with diagonal entries $a,b$ has score $(a-b)/2$.
We impose no condition on the block between the copies.

For $s$ such pairs let $Q$ project onto their joint $2s$-space.
On this group play $m$ unit rows $(u_i,v_i)/\sqrt2$. Choose
$u_i,v_i$ flat in eigenbases of the two \emph{new} signed sums within
the group, starting both sums at zero. All coordinate signs in the
two bases are available independently. Their uniform average
projection is $Q/(2s)$. As in Lemma~\ref{lem:encode}, minimize
the inner product with the current unsigned residual within this
group before receiving the next sign. For the unsigned contribution
$G_{\rm group}$ we have
\begin{equation}\label{eq:group}
 (m/(2s)-2\sqrt m)Q\pref G_{\rm group}
            \pref(m/(2s)+2\sqrt m)Q .
\end{equation}
The choices of coordinate signs leave Lemma~\ref{lem:signedroots}
valid. In either compression the new signed contribution is half
the matrix of that lemma with the \emph{same} reply sequence.

Set $w=\sqrt{m(s-1)}/(2s)$ and $z_j=h_j/\sqrt{s-1}$.
Fix $\delta>0$. Suppose the $s$ old entries in each copy lie
in an interval of width $\delta w$, and each old pair has score
at least $y$. Let $\bar a,\bar b$ denote their averages. The old
compressions are within $\delta w$ of the respective scalar matrices.
On completing the group, diagonalize the actual compressed sums,
including the old entries. Pair the $j$th largest in the first
copy with the $j$th smallest in the second. By the eigenvalue
perturbation bound and Lemma~\ref{lem:signedroots}, for all sufficiently
large $m$ the new score is at least
\[
  (\bar a-\bar b)/2+w(z_j-2\delta)\ \ge\ y+w(z_j-2\delta).
\]
Indeed the term $a_m/(2s)$ is identical in both copies. The error
from the old entries costs at most $\delta w$, and the remaining
$\delta w$ absorbs the uniform root error. Distinct groups within
a level have zero cross terms in each active compression, so their
new eigenbases can be used together. Further restriction to selected
eigenvectors preserves this property.

\subsection{A finite class with high score}
For any fixed $0<\eta<1$ there are an integer $t$ and a class of
$b$ words in $\{1,\ldots,s\}^t$ with the same letter multiplicities,
each with sum $g$ of the $z_j$ along the word, such that
\begin{equation}\label{eq:word}
      R=s^t/b>1,\qquad g>0,\qquad g^2\ge2\eta t\log R .
\end{equation}
In fact $\psi(x)=\log(s^{-1}\sum_j e^{xz_j})=x^2/2+O_s(x^3)$
as $x\to0$, by the mean and variance just computed. Fix a small
$x>0$ with $\psi(x)>\eta x^2/2$. For sufficiently large $t$,
$t\psi(x)-s\log(t+1)\ge\eta tx^2/2$. Of the at most $(t+1)^s$
multiplicity classes, one contributes at least
$e^{t\psi(x)}/(t+1)^s$ to the normalized exponential sum.
Its contribution is $e^{xg}/R$. Thus
$xg\ge\log R+\eta tx^2/2$, giving~\eqref{eq:word}.

\begin{proof}[Proof of Proposition~\ref{prop:paired}]
Choose the class above. Put $L=\log d$, $S=\sqrt{2NL}$ and
\[
    r=\lfloor\eta L/\log R\rfloor,\qquad
    m=\lfloor 2s\eta N/(rt)\rfloor .
\]
All parameters except $r,m,d,N$ are fixed. Thus $rt=\Theta(L)$
and $m\to\infty$. Use $r$ stages of $t$ levels each.
At a level apply the group procedure on disjoint sets of active
pairs, discarding unmatched pairs. On every prefix the unsigned sum
is bounded by
\[
      rt\big(m/(2s)+2\sqrt m\big)I=(\eta+o(1))NI\pref NI
\]
for large $d$. In particular, any prefix admits exact completion.

If any active entry ever has absolute value at least $4S$ at a
level boundary, stop and apply~\eqref{eq:complete} with $h=N$.
This gives $M\ge(2-o(1))S$. Otherwise, within each word prefix
group the active pairs by the two bins of their actual entries,
using intervals of width $\delta w$ in $[-4S,4S]$. There are
$O((1+S/w)^2)=O(L^2)$ bin pairs, even if $N$ grows arbitrarily fast.
Make groups of size $s$ within each bin pair. Every complete group
produces exactly one successor of each label. Discard fewer than
$s$ pairs per bin pair. The constants here and below may depend on
$s,t,\eta,\delta$.

Starting a stage with $l$ pairs, any specified prefix of length $j$
therefore has at least $l/s^j-O(L^2)$ pairs, by induction on
$j\le t$. Retain the $b$ words from~\eqref{eq:word} and forget their
labels before the next stage. The number after a stage is at least
$l/R-O(L^2)$. After $r$ stages at least
\[
      \lfloor d/4\rfloor R^{-r}-O(L^2)
\]
pairs remain, by the geometric series. The first term is of order
at least $d^{1-\eta}$, so some pair survives.

Both directions of a final pair belong to the used subspace of
every preceding level. Indeed each new direction lies in the span
of its group's old directions in that copy, and all later active
spans are nested. Hence~\eqref{eq:group} gives unsigned load at least
$rt(m/(2s)-2\sqrt m)=(\eta-o(1))N$ on either direction. The score
is at least $rw(g-2t\delta)$. Test the direction of larger absolute
signed load and use~\eqref{eq:direction}. Since $S\to\infty$, this gives
\[
 \liminf\frac{M}{S}\ge
 \min\left\{2,\frac{\eta}{2-\eta}\sqrt{\frac{s-1}{2s}}\,
             \frac{g-2t\delta}{\sqrt{2t\log R}}\right\}.
\]
The first term covers early stopping. First let $\delta$ tend to zero
with the class fixed. Use~\eqref{eq:word}, take $\eta\uparrow1$, and
then let $s\to\infty$. This proves the proposition.
\end{proof}

%% file: upper.tex
\section{A rank-one upper bound}\label{sec:rankupper}

The two signed potentials probe the same vector. Large curvature
requires that vector to have substantial mass in two spectral bands
at once. We bound their overlap in a metric determined by the unused
unsigned budget. A second estimate handles the possibility that a
small amount of spectral mass far above a band dominates the gradient.

\begin{proposition}\label{prop:upper}
Put $\delta=3/8$, $x=4/5$ and
\begin{equation}\label{eq:star}
 J=2(1+\delta)\big((2+\delta)x-\delta x^2-(1+\delta)\log(1+x)\big),
 \qquad c_*=\frac{1+x}{\sqrt{2J}}<0.832 .
\end{equation}
For $d\to\infty$ and $N/\log d\to\infty$, a player can keep the
signed norm at every prefix at most $(c_*+o(1))\sqrt{2N\log d}$
on any stream of rank-one unit projections whose total sum is at most
$NI$. The inputs may be complex.
\end{proposition}

\subsection{Metric and overlap}
Fix $\beta>0$ and set $K=\beta N$. At any instant write $C,G$ for
the signed and unsigned sums. Define
\[
 R=I+\delta(I-G/N),\quad
 X=R^{-1/2}(C-\beta G)R^{-1/2},\quad
 Y=R^{-1/2}(-C-\beta G)R^{-1/2}.
\]
Since $0\pref G\pref NI$, the matrix $D=R^{-1/2}(G/N)R^{-1/2}$
satisfies
\begin{equation}\label{eq:metric}
 0\pref D\pref I,\qquad X+Y=-2KD,\qquad
 R^{-1}=\frac{I+\delta D}{1+\delta}\pref I .
\end{equation}
If $X,Y\pref KxI$ then
$\pm C\pref Kx R+\beta G\pref K(1+x)I$, since $\delta x<1$.
On this region both spectra lie in $[-(2+x)K,xK]$.

Write $b(u)=1-\delta u$, $b_*=b(x)=7/10$ and
$u_0=-\delta/(1+2\delta)=-3/14$. Define
\[
 h(u)=2b(u)(1+\delta)\frac{1+2u}{1+u}\quad(u_0\le u\le x),
\]
extending by constant values outside this interval. The function
is positive, bounded and Lipschitz. Clearing the positive denominator
gives $1\le h\le4$ throughout.
For $u\le x$ put
\[
 A(u)=\begin{cases}
 2,&u<u_0,\\
 \dfrac{2(1+u)}{(1+\delta)(1+2u)},&u_0\le u\le x .
 \end{cases}
\]
We will use the two inequalities
\begin{equation}\label{eq:boundsH}
 \tfrac12 h(u)A(u)\le 2b(u),\qquad
 \tfrac12 h(u)\le b(u)+b_* .
\end{equation}
The first is equality on $[u_0,x]$. For the second, on this interval
multiply the difference of right and left sides by $1+u$. This gives
$13/40-291u/320+21u^2/32>0$ by its negative discriminant.
Below $u_0$ both bounds follow by monotonicity of $b$.

\begin{lemma}[Overlap in the remaining budget metric]\label{lem:overlap}
Let $P_X,P_Y$ be the spectral projections of $X,Y$ onto
$[Ku-eK,Ku+eK]$ with $u\le x$ and $0<e<1$.
For any unit $v$, put $w=R^{-1/2}v$. Uniformly,
\[
       \norm{P_X w}^2+\norm{P_Y w}^2\le A(u)+O(e).
\]
\end{lemma}
\begin{proof}
Below $u_0$ use $\norm w\le1$. Otherwise take $p,q$ in the two
respective ranges and write $T=\norm p^2+\norm q^2$,
$z=p+q$, $y=p-q$. From~\eqref{eq:metric} and the spectral widths,
\[
   |p^*(uI+D)q|\le e\norm p\norm q .
\]
Thus $z^*(uI+D)z\le y^*(uI+D)y+2eT
\le(1+u)(2T-\norm z^2)+2eT$. Rearranging gives
\[
 (1+2u)\norm z^2+z^*Dz\le 2(1+u+e)T.
\]
Since $\delta(1+2u)\le1$ and $1+2u$ is bounded away from zero,
$\norm{R^{-1/2}z}^2\le(A(u)+O(e))T$. Apply the same norm bound
to the adjoint of $(p,q)\mapsto R^{-1/2}(p+q)$.
\end{proof}

\subsection{Differentiation of the moving metric}
Fix $0<\alpha<1$. Use
\[
 g(a)=\exp\left(\alpha\beta\int_0^a h(t/K)\,dt\right),
 \qquad f(a)=\int_{-\infty}^a g(t)\,dt .
\]
In what follows $\beta\to0$ and $\beta K\to\infty$.
For all sufficiently large parameters $g$ is convex.
Indeed $\log g'=\log(\alpha\beta)+\log h(a/K)+\log g(a)$ is
increasing, since the middle term has Lipschitz constant $O(1/K)$
and the last has slope at least $\alpha\beta$.

Let the next projection be $P=vv^*$. On the segment of a move
$G$ increases at rate $P$ and $C$ at rate $\sigma P$.
Use $Z=X$ or $Y$, with $\tau=\sigma$ or $-\sigma$, respectively.
At the point of evaluation let $\mu$ be the spectral measure of $Z$
at $w=R^{-1/2}v$. Its mass is at most one. Put
\[
 q(a)=\tau-\beta+\delta a/N=\tau-\beta b(a/K),\qquad
 [k]_\mu=\iint k^{[1]}(a,c)\,d\mu(a)d\mu(c),
\]
where $k^{[1]}$ is the first divided difference, with value $k'(a)$
on the diagonal.

\begin{lemma}\label{lem:pencil}
With differentiation along the segment,
\[
 \frac{d}{ds}\tr f(Z)=\int gq\,d\mu,\qquad
 \frac{d^2}{ds^2}\tr f(Z)=[gq^2]_\mu,\qquad
 \frac{d}{ds}\int k\,d\mu=[kq]_\mu
\]
for $k$ continuously differentiable on a neighborhood of the spectra.
Here $q$ is held fixed along the segment.
\end{lemma}
\begin{proof}
Let $H$ be the numerator in $Z=R^{-1/2}HR^{-1/2}$. For a complex
variable $\zeta$ off the spectrum, put
$U(\zeta)=v^*(\zeta R-H)^{-1}v=\int(\zeta-a)^{-1}d\mu(a)$.
Over a further increment $ds$, the pencil changes by
$-ds\,q(\zeta)P$, so the determinant is multiplied by
$1-ds\,q(\zeta)U(\zeta)$ and $U$ has derivative $q(\zeta)U^2$.

First take polynomial functions. The logarithmic derivative in
$\zeta$ of the pencil determinant equals $\tr(\zeta I-Z)^{-1}$.
Integrating against $f$ on a large positively oriented circle,
with normalization $1/(2\pi i)$, differentiating in the move
parameter and integrating by parts gives the integral of $gqU$.
For the last formula integrate $kqU^2$ and take residues at the two
poles, using the derivative for repeated poles. Applying it to $gq$
gives the second formula. For general $f\in C^2$ and $k\in C^1$,
approximate $f''$ and $k'$ uniformly by polynomials on a compact
interval containing the spectra along the segment, integrating with
matching initial values. The divided differences converge uniformly
there, as do the displayed derivatives. This proves the formulas.
\end{proof}

For each side denote by $m_Z=\int g\,d\mu_Z$ its gradient mass,
by $e_Z=\int g(a)b(a/K)d\mu_Z(a)$ its budget term and by
$T_Z=[g]_{\mu_Z}$ its scalar curvature term. While $X,Y\pref KxI$,
\begin{equation}\label{eq:derivest}
 |m_Z'|+|e_Z'|=O(\beta)m_Z,\qquad
  (\tr f(Z))''=T_Z+O(\beta^2+1/N)m_Z .
\end{equation}
Indeed $0\le g^{[1]}(a,c)\le
4\alpha\beta(g(a)+g(c))/2$ by integrating $g'$ and using convexity.
For a bounded differentiable factor $p$, the product rule gives
$|[gp]_\mu|\le(4\alpha\beta\sup|p|+\sup|p'|)m_Z$.
Apply this to $p=q,b(\cdot/K)q,q^2-1$ respectively. On the stated
spectral range the last factor is $O(\beta)$ with derivative
$O(1/N)$, and $1/K=o(\beta)$.

\subsection{Curvature versus budget}
The player will choose the sign opposing the difference of the
gradient masses. The following estimate is useful even along a
segment where this difference may change sign.

\begin{lemma}\label{lem:curvature}
Put $M_0=\max(m_X,m_Y)$ and $\Delta=|m_X-m_Y|$. Uniformly on the
stated spectral range,
\[
  \tfrac12(T_X+T_Y)\le
  \alpha\beta\big(e_X+e_Y+b_*\Delta+o(M_0)\big).
\]
\end{lemma}
\begin{proof}
Choose $u$ with $g(Ku)=M_0$. Then $u\le x$, and $u\ge-2-x-o(1)$
since $\norm w^2\ge1/(1+\delta)$. Let $l=\sqrt{K/\beta}$ and
$I=[Ku-2l,Ku+2l]$. Write
\[
 p_Z=\mu_Z(I),\qquad a_Z=M_0^{-1}\int_I g\,d\mu_Z .
\]
Both numbers lie in $[0,1]$. We claim
\begin{align}
 T_Z &\le \alpha\beta M_0\big(h(u)a_Zp_Z+o(1)\big),\label{eq:curvlocal}\\
 e_Z &\ge b_*m_Z+(b(u)-b_*)M_0 a_Z-o(M_0).\label{eq:budlocal}
\end{align}
For the first bound, pairs with distance greater than $l$ contribute
at most $2M_0/l$. Among remaining pairs outside $I^2$, both points
are below $Ku-l$ or both above $Ku+l$. In the first region
$g\le M_0 e^{-\alpha\beta l}$, and in the second region the measure
is at most $e^{-\alpha\beta l}$. The bound for $g^{[1]}$ used
in~\eqref{eq:derivest} gives $o(\beta M_0)$ in either region. On
$I$ the slope factor is at most $h(u)+O(l/K)$, so integrating
$g'$ and using convexity proves~\eqref{eq:curvlocal}. For the second
bound use $b\ge b_*$ everywhere on the spectral range and
$b(a/K)=b(u)+O(l/K)$ on $I$.

By Lemma~\ref{lem:overlap}, $p_X+p_Y\le A(u)+o(1)$.
The following inequality is affine in $(a_X,a_Y)$,
\[
 \tfrac12 h(u)(a_Xp_X+a_Yp_Y)
 \le 2b_*+(b(u)-b_*)(a_X+a_Y)+o(1).
\]
It holds at $(0,0)$ by positivity, at $(1,1)$ by the overlap bound
and the first part of~\eqref{eq:boundsH}, and at both other corners
by the second part of~\eqref{eq:boundsH}. Thus it holds on the
square. Combine the two local estimates with
$2M_0=m_X+m_Y+\Delta$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:upper}]
Use $\Phi=\tr f(X)+\tr f(Y)$ and choose $\sigma$ with
$\sigma(m_X-m_Y)=-\Delta$ at the start of the step. Denote the
initial values of $e_X+e_Y,\Delta,M_0$ by $E_0,\Delta_0,M$.
Lemma~\ref{lem:pencil} gives $\Phi'(0)=-\Delta_0-\beta E_0$.
While the spectral cap is respected, integration of~\eqref{eq:derivest}
shows that $m_Z,e_Z$ change by $O(\beta M)$ during the step.
Lemma~\ref{lem:curvature} and~\eqref{eq:derivest} therefore give
$\Phi''/2\le\alpha\beta(E_0+b_*\Delta_0)+o(\beta M)$.
Since $E_0\ge b_* M$, Taylor's integral remainder yields for $0<s\le1$
\[
  \frac{\Phi(s)-\Phi(0)}s
   \le -(1-\alpha\beta b_*)\Delta_0
         -(1-\alpha)\beta E_0+o(\beta M)\le0
\]
for sufficiently large parameters, uniformly over the history.

Take $\beta=\sqrt{\log(10d)/(\alpha NJ)}$. Then $\beta\to0$,
$\beta K\to\infty$ and $g(Kx)=10d$ since $\int_0^x h(u)\,du=J$.
Initially the potential is $2df(0)\le2d/(\alpha\beta)$.
A first contact with the cap $Kx$ would give potential at least
$f(Kx)\ge g(Kx)/(4\alpha\beta)>2d/(\alpha\beta)$, by $g'\le4\alpha\beta g$.
The preceding step estimate holds up to and including first contact,
so no such contact occurs. We conclude $\norm C\le K(1+x)$ at every
prefix. Letting $\alpha\uparrow1$ proves the proposition.
\end{proof}

%% file: balanced.tex
\section{The sharp constant under a prefix constraint}\label{sec:balanced}

We now impose a bound on the entire unsigned trajectory. This gives a
case in which the leading constant can be identified. We prove Theorem~\ref{th:balanced}. Its lower bound
must maintain the prefix constraint even while preparing extra
dimensions for the final completion.

\subsection{Upper bound}
Use the proof of Proposition~\ref{prop:upper} with $R=I$, $\delta=0$,
$x=1$ and $b\equiv b_*=1$. Fix $0<\xi<1/2$. Use $h=2$ on
$(-\infty,\xi]$, $h=4$ on $[2\xi,\infty)$ and interpolate linearly.
For $u\le\xi$ the two masses in Lemma~\ref{lem:curvature} sum to at
most two. For $u>\xi$ the two bands have overlap $o(1)$ in operator
norm. Indeed, on every segment $G$ is within $W$ of a nonnegative
scalar matrix $aI$, by convexity. For unit $p,q$ in the two bands,
\[
        |(Ku+\beta a)p^*q|\le\beta W+2\sqrt{K/\beta}
\]
by taking the matrix element of $X+Y=-2\beta G$. Dividing by
$K\xi$ proves the claim. Thus the two masses sum to at most $1+o(1)$
in this case, and the bounds used at all four corners in the curvature
lemma hold. Take $J=\int_0^1 h(u)\,du$ and
$\beta=\sqrt{\log(10d)/(\alpha NJ)}$ as before. The prefix norm is
at most $2\beta N$. Let $\alpha\uparrow1$ and $\xi\downarrow0$,
so $J\to4$.

\subsection{A partially filled auxiliary space}
The completion in Lemma~\ref{lem:complete} keeps a whole copy unused
until the last stage. This would violate~\eqref{eq:balanced}. Filling
that copy earlier creates an unknown signed load, which the player
can use to offset the discrepancy. We first identify the exact
freedom it gives.

\begin{lemma}[Common scalar]\label{lem:scalar}
Suppose a partial frame lies in the orthogonal direct sum of two
subspaces of equal dimension and has block-diagonal unsigned sum
$(NI-D)\oplus(N-a)I$, where $0\pref D\pref NI$ and $8\le a\le N$ is an
integer. Suppose the signed compressions to these two subspaces are $C$
and $H$. There is a unit
completion such that, writing $M$ for the final signed norm and
$p=\tr H/(a\dim H)$, one has
\[
 |p|\le1+M/a,\qquad
 \norm{C-pD}\le M+\frac{\norm D}{a-4}\big(M+4+4|p|\big).
\]
Here $\dim H$ denotes the dimension of the auxiliary space.
\end{lemma}
\begin{proof}
Choose an auxiliary orthonormal basis in which $H$ has constant
diagonal $pa$ by the zero-diagonal argument of Lemma~\ref{lem:diag}.
All added rows together have unsigned auxiliary compression $aI$,
so $|pa|\le M+a$. Use the construction in Lemma~\ref{lem:complete}
with $a$ replacing $N$ in the choice of the multiplicities only,
and with $D$ the deficit in the first space. The residual auxiliary
entries $s_i$ are in $[2,4)$ and have integral sum by the same trace
argument. For each index let $c_i$ be the average sign on its
bridge rows. Testing the auxiliary diagonal gives
$|pa+c_i(a-s_i)|\le M+4$, hence
$|c_i+p|\le(M+4+4|p|)/(a-4)$. The main signed compression at the
end is $C+\sum_i c_i r_i u_iu_i^*$ in the notation of that lemma.
Subtracting $\sum_i(c_i+p)r_i u_iu_i^*$ proves the estimate.
\end{proof}

\subsection{Simultaneous tests for the unknown scalar}
Write $S=\sqrt{2NL}$. Fix a block size $s\ge2$ and a small
$0<\eta<1/4$. Choose a small constant $\lambda>0$ depending only
on $s,\eta$ and set
\[
 T=\left\lfloor\frac{2(1-\eta)L}{\lambda^2}\right\rfloor,\qquad
 m=\left\lfloor\frac{2s(N-cS)}{T}\right\rfloor,\qquad
 w=\frac{\sqrt{m(s-1)}}{2s}.
\]
Here $c$ is a sufficiently large constant depending on $s,\lambda$.
Then $m\to\infty$, $T=\Theta(L)$ and $T\sqrt m=O_{s,\lambda}(S)$.
Choose $c$ so that $Tm/(2s)+2T\sqrt m<N$ eventually. In particular
all deficits below are bounded by $C_0 S$ for a constant $C_0$
independent of the number of tests.

The following adversary knows neither the scalar from
Lemma~\ref{lem:scalar} nor the future signs. It runs the same construction
with several shifts in disjoint spaces. Only at the end of the proof do
we identify one shift on which the comparison is useful.

Take a finite mesh $\mathcal P\subset[-1,1]$ with covering radius
$\zeta>0$. The main space contains one test for each $p_0\in\mathcal P$,
using two copies of $\R^n$ where $n=\lfloor d/(4|\mathcal P|)\rfloor$.
Use an auxiliary space of dimension $2n|\mathcal P|$ and fill all
remaining coordinates separately. In the main space play $T$ levels.
In a test track the two diagonal compressions of
\begin{equation}\label{eq:shift}
                          C+p_0G ,
\end{equation}
where $G,C$ are its current unsigned and signed sums. Initially all
$n$ pairs are active. In each test group the active pairs by the
two bins of their current entries as in Section~\ref{sec:paired},
now with bin width $\epsilon w$ for a small fixed $\epsilon>0$.
Use groups of size $s$ within each bin pair and retire unmatched
pairs. For each group make the $m$ moves of that section, choosing
the flat bases for the new sums with coefficients $\sigma_i+p_0$
in place of $\sigma_i$. The same unsigned estimate~\eqref{eq:group}
holds since the candidate average is unaffected.

Complete each level on the orthogonal complement of the used main
subspace with $\lfloor m/(2s)\rfloor$ copies of a basis. This includes
directions newly retired at that level. Later groups stay within
the active span, so this filling has zero compression there. The
main unsigned sum after $j$ levels is within $2j\sqrt m+ j$ of
$(jm/(2s))I$, and is at most $j(m/(2s)+2\sqrt m)I$. Thus the
final main deficit obeys $0\pref D\pref C_0 S I$ after increasing
$C_0$ if necessary.

Take $a=\lfloor S\min\{L,\sqrt{W/S}\}\rfloor$, so that $S=o(a)$,
$a=o(W)$ and $a\le SL$. Play each level in $m$ ticks. Each live
group makes one move per tick, using its own earlier replies. At
tick $i$ of a level the inactive main directions have received
$\lfloor i/(2s)\rfloor$ copies apiece in that level. At global tick
$j$ give every auxiliary coordinate a cumulative
$\lfloor j(N-a)/(Tm)\rfloor$ copies and every leftover coordinate
$\lfloor jN/(Tm)\rfloor$ copies. These instructions prescribe unit
rows in any fixed order within a tick.

The residual estimate~\eqref{eq:group} holds after any $i$ moves of
a block with $i$ in place of $m$. At tick boundaries every main
eigenvalue is therefore within $O(T\sqrt m+T)=O(S)$ of $j/(2s)$,
which differs from $jN/(Tm)$ by $O(S)$. The other eigenvalues
are within $a+1$ of $jN/(Tm)$. Monotonicity between successive
ticks costs at most a constant more. Thus the spectral diameter is
at most $2a$ eventually. The final completion in
Lemma~\ref{lem:scalar} has all remaining deficits at most
$\max(C_0S,a)$, so monotonicity up to $NI$ bounds the diameter during
that completion as well. Since the mean eigenvalue at step $i$ is
$i/d$, this establishes~\eqref{eq:balanced}.

\paragraph{Locking a large spread.}
Just before each level, check the spectral diameter of the current
signed sum on the whole space. If it exceeds $12a$, choose orthogonal
extreme eigenvectors and finish as follows. The remaining unsigned
deficit $D_0$ has minimum eigenvalue at least two for large $d$.
Indeed at least one full level remains, the auxiliary deficit is at
least $a$, the leftover deficit is at least $\lfloor N/T\rfloor$,
and in the main space the upper estimate after $T-1$ levels leaves
at least $m/(2s)$ by the choice of $c$. Append
$\lfloor\la_{\min}(D_0)\rfloor-2$ copies of an orthonormal basis
containing the two bisectors of the chosen eigenvectors. Each basis
row has equal squared projections on the two witnesses. Their signed
load difference is therefore unchanged for every reply. Complete the
remaining deficit by the direct diagonal construction in
Lemma~\ref{lem:complete}, in the same space. Its spectrum lies in
$[2,2a+3]$ and its trace is integral. The final norm is at least
$6a-(2a+3)>S$. The basis cycles increase the unsigned diameter by
at most one even at intermediate times, and the last filling keeps
it at most $2a+3$. This branch is also legal. We may henceforth
assume there was no such stop.

If $M>S$ the desired bound holds. Otherwise Lemma~\ref{lem:scalar}
gives $|p|\le1+o(1)$ and $\norm{C-pD}\le M+o(S)$ in the main space.
Here $C,G$ denote the sums just before completion. For some mesh
point $p_0$ the entire corresponding test satisfies
\begin{equation}\label{eq:matching}
        \norm{C+p_0G-p_0NI}\le M+C_0\zeta S+o(S),
\end{equation}
by compression and $D=NI-G$. Every test has already been played.
There is no need to know this point during play.

\subsection{Following a path in the matching test}
Fix one realized play and this matching test. In a group write
$\gamma=m^{-1}\sum_i\sigma_i$ and
\[
 v=1+p_0^2+2p_0\gamma=m^{-1}\sum_i(\sigma_i+p_0)^2\in[0,4].
\]
The proof of Lemma~\ref{lem:signedroots} with coefficients
$\sigma_i+p_0$ gives the monic centered polynomial
$\exp(-vD_z^2/2+O_s(m^{-1/2}))z^s$, with $D_z=\partial_z$.
The error is uniform since the coefficients are bounded by two.
Continuity on the compact range $0\le v\le4$ gives roots
$\sqrt v\, h_j+o_s(1)$ uniformly, including $v=0$.

For a parent pair with entries $A,B$ in~\eqref{eq:shift}, any one
of the $s$ parents in this group can be associated to any output
label $j$. By the two bin bounds and opposite ordering, the new
entries obey
\[
 \begin{split}
   A'&=A+\tfrac{m}{2s}(\gamma+p_0)+w\sqrt v\,z_j+e_1,\\
   B'&=B+\tfrac{m}{2s}(\gamma+p_0)-w\sqrt v\,z_j+e_2,
 \end{split}
 \qquad |e_i|\le 2\epsilon w
\]
eventually. On any path surviving all $T$ levels, summing the two
identities and using~\eqref{eq:matching} gives
\[
 \frac{m}{2s}\sum_{j=1}^T(\gamma_j+p_0)=p_0N+O(S+Tw).
\]
Since $Tm/(2s)=N-O(S)$ and $Tw=O(S)$, uniformly over surviving paths
\begin{equation}\label{eq:varpath}
       T^{-1}\sum_{j=1}^T\gamma_j=o(1),\qquad
       T^{-1}\sum_{j=1}^T v_j=1+p_0^2+o(1).
\end{equation}
The score $(A-B)/2$ at the endpoint is at least
$w\sum_{j=1}^T Y_j-2\epsilon wT$, where $Y_j=\sqrt{v_j}\,z_i$
when label $i$ is followed at level $j$.

Consider an auxiliary random path, starting uniformly among the
$n$ initial pairs. A path at an unmatched pair dies. Otherwise
choose the next label uniformly in the current group. Each active
pair at any level has probability at most $1/n$ by induction, since
each child has $s$ parents giving it probability $1/s$.
At the start of each level the signed diameter is at most $12a$
and the unsigned diameter at most $2a$. Thus all entries of the
shifted compression lie in an interval of width at most $14a$,
irrespective of its center. The number of retired pairs per level
is at most $O_s((1+a/(\epsilon w))^2)$.
This is polynomial in $L$, since $a\le SL$ and $S/w=O(L)$.
Thus under the reference law
\begin{equation}\label{eq:death}
       \Prob(\text{death})\le \exp(-L+o(L)).
\end{equation}
Conditional on a live group the centered
increment $Y_j$ has variance $v_j$ and is bounded by a constant
depending on $s$. Set increments and variances to zero after death.

Change the conditional label probabilities to
$(1+\lambda Y_j)/s$ while the cumulative tilted variance before this
step is below $(1-\eta)T$. Once this threshold is reached, use
the reference probabilities for all later steps. Choose $\lambda$
so small that each factor is positive. Write $V$ for the sum of the
$v_j$ over tilted steps. Then $V\le(1-\eta)T+4$, and on every
surviving path $V\ge(1-\eta)T$ by~\eqref{eq:varpath}.
Under the changed law the conditional means of $Y_j$ are
$\lambda v_j$ on tilted steps and zero afterwards. The conditional
means of the log likelihood increments on tilted steps are
\[
   \frac1s\sum_{i=1}^s(1+\lambda\sqrt{v_j}z_i)
                  \log(1+\lambda\sqrt{v_j}z_i)
     \le (1/2+O_s(\lambda))\lambda^2 v_j,
\]
by Taylor expansion. Subtracting the conditional means in each
sum gives martingale differences with total second moment $O_s(T)$.
Chebyshev's inequality therefore shows, with probability $1-o(1)$
under the changed law, that
\[
 \sum_{j=1}^T Y_j\ge\lambda V-o(T),\qquad
 \log\frac{d\Prob_{\rm tilt}}{d\Prob_{\rm ref}}
    \le (1/2+O_s(\lambda))\lambda^2 V+o(T)
    \le (1-\eta/2)L .
\]
For the last step choose $\lambda$ sufficiently small at fixed
$s,\eta$. On the displayed likelihood event, the tilted probability
of death is at most $e^{(1-\eta/2)L}$ times~\eqref{eq:death}.
A surviving path satisfying both bounds therefore exists.
This argument selects a path in the already realized array of groups.
It does not prescribe any of the player's signs.

Combining its score with~\eqref{eq:matching} yields
\[
 \frac{M}{S}\ge
   \sqrt{\frac{s-1}{2s}}\sqrt{1-\eta}
       \left(1-\eta-\frac{2\epsilon}{\lambda}\right)
       -C_0\zeta-o(1).
\]
First take the limit inferior in $d$, then send $\epsilon,\zeta$
to zero for fixed $s,\eta,\lambda$. Taking $\eta\downarrow0$
and finally $s\to\infty$ proves Theorem~\ref{th:balanced}.

%% file: limits.tex
\section{Two limits of the estimates}\label{sec:limits}

Here we identify two obstructions to improving the constants by
optimizing a single part of the argument. Neither is a bound on
the unrestricted game.

\begin{proposition}[Cost of retaining words]\label{prop:wordcost}
For the alphabet $z_1,\ldots,z_s$ of Section~\ref{sec:paired}, suppose
$b$ words among the $s^t$ words of length $t$ have sum at least
$g>0$. Then $g^2\le2t\log(s^t/b)$.
\end{proposition}
\begin{proof}
The monic polynomial $p(z)=\exp(-D^2/2)z^s$ satisfies
$p''-zp'+sp=0$, as is seen by comparing coefficients. Its roots
are real by Lemma~\ref{lem:signedroots} and simple since a common
zero of $p,p'$ would force all derivatives to vanish. Evaluating
$p''/p'$ at a root and rescaling gives
\[
             z_i=\frac2{s-1}\sum_{j\ne i}\frac1{z_i-z_j}.
\]
For $M(x)=s^{-1}\sum_i e^{xz_i}$ and $x\ge0$, symmetrization and the
trapezoid bound for a convex function give
\[
 M'(x)=\frac{2}{s(s-1)}\sum_{i<j}
           \frac{e^{xz_i}-e^{xz_j}}{z_i-z_j}
 \le\frac{x}{s(s-1)}\sum_{i<j}(e^{xz_i}+e^{xz_j})=xM(x).
\]
Hence $(b/s^t)e^{xg}\le M(x)^t\le e^{tx^2/2}$. Set $x=g/t$.
\end{proof}

In particular, the word factor $g/\sqrt{2t\log R}$ in the proof
of Proposition~\ref{prop:paired} is at most one even if several
multiplicity classes are combined at a common threshold.
The limiting estimate from these scores is therefore at most
$1/\sqrt2$. Additional information from the underlying matrices could
still yield a larger payoff.

\paragraph{A sharp overlap example.}
For $0<u\le x$ put $D=\diag(0,1)$ and
\[
 X=K\begin{pmatrix}0&\sqrt{u(1+u)}\\
                     \sqrt{u(1+u)}&-1\end{pmatrix},\qquad
 Y=-2KD-X,\qquad R^{-1}=\frac{I+\delta D}{1+\delta}.
\]
Both matrices have eigenvalues $Ku,-K(1+u)$. With $v=e_1$, the sum of the two squared projections of
$R^{-1/2}v$ onto the top eigenspaces is exactly $A(u)$. Thus the
overlap bound in Lemma~\ref{lem:overlap} is sharp under the stated
matrix identities. The example need not arise from play. Indeed
$G$ would vanish on the first coordinate, which would force $C$
to vanish there as well. A sharper argument could use this
additional relation or information accumulated over time.

%% file: verification.tex
\section{Scope of formal verification}\label{sec:certificates}

Two supplementary certificates cover the real lower bounds in
Section~\ref{sec:frames}. They use the Euclidean operator norm.
The adversary is represented by a finite binary tree, one vector at
each node. Both children must satisfy the continuation requirement.
The exported theorem also represents this tree as a map $f$ from
sign streams to vector lists. With indices starting at zero, agreement
of two streams for $j<i$ implies agreement of the first $i+1$ vectors.
Every list has length $Nd$, all rows have norm one, and the frame
operator is exactly $NI$. This gives a lower bound for the minimax
value in the introduction without needing a minimax interchange.

\begin{center}
\small
\begin{tabular}{lll}
\hline
Certificate & Lean declaration (short name) & Result\\
\hline
\texttt{uniform} & \texttt{tight\_completion} & \eqref{eq:complete} for bounded coefficients\\
 & \texttt{online\_tight\_frames} & Proposition~\ref{prop:certified}, uniform bound\\
\texttt{dense} & \texttt{local\_forms} & directional bound \eqref{eq:direction}\\
 & \texttt{dense\_finite} & finite estimate \eqref{eq:class}\\
 & \texttt{dense\_half} & Proposition~\ref{prop:half}, uniform thresholds\\
 & \texttt{dense\_liminf} & normalized lower limit at least $1/2$\\
\hline
\end{tabular}
\end{center}

For explicit thresholds in Proposition~\ref{prop:half}, take $u=1-\eta$
and $K=2^t/(q-1)$. The proof accepts
\[
 A=\max\left\{8,\frac4u,\frac{\log(8(1+K))}{u},\frac{\log q}{\eta u}\right\},
 \qquad
 B=\max\left\{1,\frac{t}{4\eta\log q}
                         \max\left(1+\frac{64}{u^2},\frac1u\right)\right\}.
\]
A third certificate, \texttt{parts}, verifies selected reductions
of Sections~\ref{sec:paired}--\ref{sec:balanced}. It includes the signed score comparison with bounded
errors, the overlap inequality for vectors satisfying the two
spectral residual bounds, the four-corner calculation, and
$c_*<0.831621$ for the expression in~\eqref{eq:star}. It also checks
scalar estimates in the auxiliary-space and tilted-path arguments.

The certificates are bundled under \texttt{anc/proofs/} together with
their transitive dependencies and \texttt{lean-toolchain} files
(Lean 4.37.1). The exported declarations use no custom axioms beyond
propositional extensionality, classical choice, and quotient
soundness. The stronger lower bound in Section~\ref{sec:paired}, the
upper bound in Section~\ref{sec:rankupper} and the sharp constant in
Section~\ref{sec:balanced} have paper proofs. Their full arguments,
including spectral convergence, pencil differentiation and the
probability estimates, have not been formalized. No certificate
covers the whole article.